\documentclass[12pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,booktabs,array,microtype,xcolor,fancyhdr}
\usepackage[textwidth=5.36in,textheight=7.94in,centering,headheight=17pt,headsep=17pt,footskip=27pt]{geometry}
\definecolor{ink}{HTML}{162E46}
\definecolor{sea}{HTML}{00665F}
\definecolor{stone}{HTML}{466172}
\usepackage[colorlinks=true,linkcolor=sea,citecolor=sea,urlcolor=sea,pdfdisplaydoctitle,bookmarksnumbered,bookmarksopen=false]{hyperref}
\hypersetup{pdftitle={Eliminating universal quantifiers by polynomial fillings},pdfauthor={},pdfsubject={Linear algebra and topological coverage certificates},pdfkeywords={span programs, homology, uncertainty, polytopes, matching}}
\pdftrailerid{}
\input{glyphtounicode}\pdfgentounicode=1
\allowdisplaybreaks[2]
\renewcommand{\sectionmark}[1]{\markboth{Section \thesection}{}}

\makeatletter
\renewcommand\section{\@startsection{section}{1}{\z@}{-3.3ex \@plus -1ex \@minus -.2ex}{2.1ex \@plus .2ex}{\normalfont\Large\bfseries\color{ink}\raggedright}}
\renewcommand\subsection{\@startsection{subsection}{2}{\z@}{-3.1ex \@plus -1ex \@minus -.2ex}{1.35ex \@plus .2ex}{\normalfont\large\bfseries\color{sea}\raggedright}}
\makeatother
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}

\newcommand{\F}{\mathbb F}
\newcommand{\Span}{\operatorname{span}}
\newcommand{\im}{\operatorname{im}}

\newcommand{\bd}{\partial}

\newcommand{\Q}{\mathbb Q}

\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries\color{ink}Eliminating universal quantifiers\\[5pt] by polynomial fillings\par}
\end{center}

\begin{abstract}
A vector is available only where its assigned region contains a real
parameter. We ask whether every parameter admits a representation of a
given target by available vectors. On a polytope of dimension $d$ with
closed convex regions, we give one linear system over the original
field. It needs one column per intersecting family of size $d+1$,
including faces used to mark the boundary, and one vector equation per
intersecting family of size $d$. Any subset of the input vectors may be
disabled after construction.

The proof fills a boundary cycle with formal polynomial coefficients.
Cancellation on each face reduces the certificate to a signed sum of
the input vectors. A puncture detects infeasibility. We give a relative
version for triangulated spaces, recover separating parameters, and
use Frobenius to represent all targets at once in positive
characteristic. Independent parameters on a network can be eliminated
locally by passing sets of dual witnesses.

We apply the construction to parameter-dependent matching and to
allocations made after both a preparation and valuations are revealed.
The general matching reduction uses a rational function field.
Structural hypotheses on signs or local interfaces give numerical
tests and make their size explicit.
\end{abstract}
\clearpage
\tableofcontents
\clearpage

\clearpage
\section{Availability, order of choice and the main result}

Suppose one must read off a linear function from a collection of
sensors. Every sensor works on a known closed region of the parameter
space. The regions may overlap, and the working sensors at one point
may differ completely from those at another point. The requirement is
to recover the same function at every point, with freedom to change
the decoding coefficients after seeing the point. How much information
about the regions is necessary to certify this requirement?

Fix a field $F$, an $r$-dimensional vector space $V$ over $F$, a
nonzero vector $b\in V$, and vectors $a_1,\ldots,a_m\in V$.
A nonempty real polytope $P$ of affine dimension $d$ carries closed
convex sets $C_i\subseteq P$. We allow empty sets and repeated data.
For $S\subseteq\{1,\ldots,m\}$ write
\[
 W_S(x)=\Span_F\{a_i:i\in S,\ x\in C_i\},\qquad
 U_S=\bigcap_{x\in P} W_S(x).
\]
The empty span is zero. In the sensor example an unknown message is
$\mu\in V^*$. Reading sensor $i$ gives $\mu(a_i)$, and the desired
value is $\mu(b)$. Two messages with the same observations can give
different answers exactly when a functional annihilates the available
columns and is nonzero on $b$. Thus $b\in U_S$ is precisely the
requirement, even allowing arbitrary decoding functions.

\subsection{A matrix using only input labels}

Attach the $f$ facets of $P$ as additional sets with common label
$b$. Index sets by vertices and call a subfamily a face if its
intersection is nonempty. This is the nerve convention, with a face
of size $j+1$ called a $j$-simplex. Order all vertices once. Put
$v_i=a_i$ on the original vertices and $v_i=b$ on the facets.
For the moment assume $d\ge1$.

We call the faces of size $d$ ridges, referring to the
$d$-skeleton even when the nerve has higher-dimensional faces.
The marks distinguish an original region that happens to lie on
the boundary from a facet inserted solely to describe the domain.
Only the original vertex is subject to its input bit.

\begin{theorem}[Incidence test]\label{th:main}
There is a chain $z$ on the facet vertices, fixed independently of
the response vectors and $S$, with the following property. For each
intersecting family $\sigma$ of size $d+1$ give one scalar unknown
$c_\sigma$. Set it equal to zero if $\sigma$ contains a disabled
original index. Then $b\in U_S$ if and only if
\begin{equation}\label{eq:inc}
 \sum_{\substack{\sigma=\tau\cup\{i\}\\ i\notin\tau}}
        [\sigma:\tau]\,c_\sigma v_i=z_\tau b
       \qquad (|\tau|=d)
\end{equation}
on every intersecting family $\tau$ of size $d$. In this notation
$\sigma=\tau\cup\{i\}$ ranges over faces of the nerve and the
incidence sign is $(-1)^j$ when $i$ occupies position $j$, starting
from zero. The coefficient $z_\tau$ vanishes unless all indices in
$\tau$ are facets.

There are at most $\binom{m+f}{d+1}$ columns and
$r\binom{m+f}{d}$ scalar rows. Every column has at most $d+1$
nonzero vector blocks. The geometric inputs are the intersection
bits through size $d+1$ and the marked facet vertices. In particular
the number of inequalities defining a single $C_i$ does not enter
the matrix size.
\end{theorem}

The choice of $z$ is a boundary orientation, computed from the
facet nerve. Section~\ref{sec:filling} proves the polynomial version
first in a simple polytope. Section~\ref{sec:compact} proves
Theorem~\ref{th:main} in the stated generality, including the
construction of $z$. A point as parameter domain needs only the
original span test. For a zero target the answer is always positive.

A filter $S$ can fluctuate between uses of the matrix. The underlying
system does not change, only which columns are offered. One can
view this as a monotone span program whose inputs are conjunctions
of bounded size. We will also describe an ordinary one-bit-per-column
implementation. A formulation by testing all cells of
a common refining arrangement pays for the geometric descriptions of
the individual regions. That formulation can be effective for explicit
polytopes and serves as a useful comparison below.

\subsection{Why the omitted index supplies the coefficient}

There are two ways to read \eqref{eq:inc}. At a response face the
equation imposes equilibrium of the labels on its cofaces. At a
boundary face the prescribed defect is a multiple of the target.
To see the link to coverage, apply a functional $\lambda$ to each
equation and multiply by $\prod_{j\in\tau}\lambda(v_j)$. One obtains
an ordinary boundary equation with scalar coefficients
\[
       c_\sigma\prod_{i\in\sigma}\lambda(v_i).
\]
At a point where representation fails, choose a separator
$\lambda(b)=1$ that kills every usable label. All simplices surviving
the specialization now live in a nerve that misses this point.
That nerve cannot support a filling of the boundary.

The harder direction uses a separate local representation at each
cell of a subdivision. A flag of length $d+1$ gives one determinant
of local coefficients, multiplied by a product of labels. The
polynomial ring retains this product even when every numerical
choice of a functional would destroy one of its factors. Cancelling
the product \emph{formally} on each face gives the vector equations.
This explains why the final matrix has no dependence on a basis of
high-degree polynomials.

\begin{example}[A vector flow on an interval]\label{ex:int}
Let $P=[0,1]$, and use the left and right endpoints as the two
additional vertices. The columns are indexed by pairs of intersecting
regions. Regard $c_{ij}=-c_{ji}$ as a flow on that graph, with
orientations adjusted for the signs in \eqref{eq:inc}. At each
vertex $i$ the incident sum is weighted by the \emph{other} vector
$v_j$. The two boundary defects are $b$ and $-b$. This is a
vector equation with just one scalar per edge.

For instance take $b=e_1$, $A=[0,1/2]$, $B=[1/2,1]$, and an
always available sensor $D=P$ with labels
\[
       v_A=e_1,\qquad v_B=e_1+e_2,\qquad v_D=e_2 .
\]
In vertex order $L,A,B,D,R$ put coefficient one on each edge of
the path $L,A,B,R$. Put coefficient minus one on $A,D$ and on
$D,R$. The defect at $A$ is $e_1-(e_1+e_2)+e_2=0$. At $D$ it is
$-e_1+e_1=0$. At $B$ the two labels it sees are both $e_1$.
The endpoint defects have the prescribed values. There is no
single fixed contribution from $A,B$ serving both half-intervals.
\end{example}

\subsection{Relation with coverage and linear computation}

Karchmer and Wigderson introduced span programs as a model of
computation \cite{KW}. The gate on an original column here is the
conjunction of an external bit with a geometric event. We retain the
external bits while eliminating a \emph{common} geometric variable.
Giving a fresh copy of the variable to each occurrence would change
the predicate.

The scalar case $V=F$, $a_i=b=1$ belongs to the setting of
homological coverage. In the sensor literature de Silva and Ghrist
give homological certificates with geometric information inferred
from communication data \cite{dSG}. We assume the intersection bits
themselves are available. The distinction between closed and open
covers, the role of naturality, and the construction of nerve maps for
closed convex sets are addressed in \cite{Nerve}. We give the chain
arguments that we use, including the boundary normalization, because
the formal weights and prescribed coefficients are important here.

For explicit linear inequalities there is a familiar alternative based
on arrangements of hyperplanes \cite{Zas}. In fixed dimension the
number of chambers grows polynomially in the number of hyperplanes.
Taking a block diagonal sum of all chamber tests gives an ordinary
linear representation of the intersection of attainable spaces.
Our objective is different in two respects. First we bound the
certificate in terms of the number of regions, even when the regions
have complicated boundaries. Second we localize the required data
to intersections of bounded order. This is useful when intersections
come from an oracle or from local active-set certificates.

\subsection{Further results and scope}

Section~\ref{sec:relative} replaces the boundary of a polytope by a
relative cycle in a finite simplicial pair. It also treats closed
parameter spaces, where a filling with zero boundary alone would
admit the zero chain for every input.
Section~\ref{sec:variants} gives lower-bound examples, certificates
and ways of handling changes of representation.
Section~\ref{sec:char} treats unknown targets and explains what
one can extract by adaptive tests over an arbitrary field.
Section~\ref{sec:interfaces} turns a global inconsistent system into
local messages. Section~\ref{sec:algebra} makes the cut dimensions
and the possible nonlinearity of those messages precise.

The remaining sections develop one family of applications in detail.
A path sum implements a local test by linear equations. A determinant
or Pfaffian may lose solutions by cancellation. We first show how to
preserve supports on a planar exterior, then how to correct signs on
a tree with parity conditions. The corrected formula is used in a
parametric matching problem. Finally we treat assignments of bundles
chosen before valuations are known. Here universal quantification
over legal preparations coexists with universal quantification over a
continuum of valuations. The order of the decisions matters even in
examples with only one real parameter.

The conclusions about matching distinguish a polynomial description
over a rational function field from a deterministic numerical
algorithm. The latter requires the stated additional hypotheses. The
allocation results concern fixed preparations or constrained families
of preparations. They do not decide existence of envy-free allocations
up to any good for unrestricted additive valuations.

\clearpage
\section{The polynomial certificate on a simple polytope}\label{sec:filling}
Let $P$ be a simple convex polytope of dimension $d\ge1$ in its affine
hull. Simple means exactly $d$ facets meet at every vertex. Let $C_i$
be finitely many closed polytopes in $P$, including possibly empty or
lower-dimensional ones. Give each a vector $a_i$ over a field $F$ in
a common space of dimension $r$ and fix a nonzero target $b$.
Some indices can be disabled. For every choice of the enabled set $S$
we encode

\[
 \forall x\in P\quad b\in
 \operatorname{span}_F\{a_i:i\in S,\ x\in C_i\}.                 \tag{F1}
\]

The coefficients expressing membership may depend on $x$. Even a
continuum of choices is allowed. For $a_i=b=1$ this asks if the
enabled regions cover. For incidence vectors it can ask for a
connection or a flow. Linear codes, interpolation and the matrix
constructions in the matching application use the same statement.

\textbf{Theorem.} There is one finite linear span test over the \textbf{same field}
for (F1). Each new column requires at most $d+1$ original indices to be
enabled. Its geometry uses only nonempty intersections of at most $d+1$
sets, counting facets as sets. With $m$ regions and $f$ facets, the
number of columns is at most

\[
 \binom{m+f}{d+1}\binom{r+d}{d+1},
\]

and the row count is at most $\binom{m+f}{d}\binom{r+d}{d+1}$.
The test can be made before $S$ is known. In dimension zero just keep
columns present at the point. A zero target needs no test.

This combines the span-program viewpoint of
Karchmer and Wigderson \cite{KW}
with homological coverage, as in the sensor problem of
de Silva and Ghrist \cite{dSG}.
The issue here is that there may be exponentially many ways of spanning
the target and even infinitely many separating functionals. The proof
does not enumerate either family.

\subsection{Building a filling matrix}

Change basis so $b$ is the first coordinate vector. Put
$\lambda=(1,Y_2,\ldots,Y_r)$, a formal row, and $L_i=\lambda a_i$.
Work in the ordinary polynomial ring, even for a finite field.
No identification of polynomial functions on the field is needed.

Include the facets of $P$ as additional, always enabled regions, with
label $L=1$. The nerve $N$ has a vertex per region or facet and a
simplex for every nonempty intersection. Indices distinguish coincident
sets. Its facet-only subcomplex $D$ is the boundary complex of the
polar polytope, after translating an interior point to the origin in
the affine hull. Let $z$ be its oriented fundamental cycle. In dimension
one use the difference of the two endpoints. Fix coherent signs once.

For each oriented $d$-simplex $\sigma$ of $N$ (one orientation per
simplex), let $J_\sigma$ be the set of its nonfacet indices. Offer the
following vector-valued polynomials as columns

\[
 \partial[\sigma]\,
 \Big(\prod_{i\in J_\sigma}L_i\Big)Y^\alpha ,
 \qquad |\alpha|\le d+1-|J_\sigma|.                           \tag{F2}
\]

Enable this whole list exactly when $J_\sigma\subseteq S$. Expand in
the basis of oriented $(d-1)$-simplices times monomials of total degree
at most $d+1$. The target is $z$ at degree zero with all other
coefficients zero. Counting simplices and monomials gives the bounds.

Equivalently, ask for a chain $c$ supported on enabled simplices with
$\partial c=z$. Require each coefficient to be a multiple of its label
product with the indicated bound on the remaining degree. All its
unknowns enter linearly.

\subsection{From a filling to coverage}

Suppose (F1) fails at some point. The success locus is closed, being
a finite union over spanning subfamilies of their closed intersections.
Thus there is a failure point $p$ in the relative interior of $P$.
Choose a functional $\lambda_0$ equal to one on $b$ and zero on all
enabled vectors at $p$. Evaluate (F2) there. The resulting filling uses
only facets and enabled regions with $\lambda_0 a_i\ne0$. Their union
$U$ misses $p$.

Map the barycentric subdivision of their nerve into $U$. For each
nonempty simplex choose a point of its common intersection as the
image of the corresponding subdivision vertex. Extend affinely on
flags of nested simplices. The image of a flag belongs to every
region in its smallest simplex by convexity. On facet-only simplices
choose the barycenter of the corresponding face of $P$. On the
subdivided $D$ this is a homeomorphism onto $\partial P$, since the
face orders are reversed. Consequently the evaluated chain would
bound the fundamental class of $\partial P$ inside $P$ minus $p$.
Radial projection from $p$ onto $\partial P$ rules this out, using
reduced homology in dimension one. This proves sufficiency.

\subsection{From coverage to a bounded-degree filling}

Cut $P$ along the defining hyperplanes of every region and take the
resulting polyhedral subdivision, including boundary faces. Each
region is a union of closed cells. For an interior cell $\tau$
(meaning one not contained in the boundary), apply (F1) at a relative
interior point. Every region used at that point contains all of
$\tau$. Choose coefficients $q_{\tau i}$ supported on such enabled
regions with $\sum_i q_{\tau i}a_i=b$. Attach to $\tau$ the formal
zero-chain

\[
 u_\tau=\sum_i q_{\tau i} L_i[i].
\]

Its coefficients sum to one as a polynomial identity. For a boundary
cell use the vertex of any facet containing the cell, also of total
mass one.

In the barycentric subdivision a simplex is a flag
$\tau_0\subsetneq\cdots\subsetneq\tau_j$. Send it to the alternating
multilinear expansion of

\[
 [u_{\tau_0},\ldots,u_{\tau_j}] .
\]

This means we choose one vertex from each formal sum and multiply the
coefficients. Repeated vertices give zero and permutations carry
their signs. Every chosen set contains $\tau_0$, so the image lies
in the nerve. Deleting a factor in the boundary sums its coefficients
to one. Hence the expansion commutes with boundary, including when
repetitions cancel. In degree $d$ every term has the required label
product, with no further polynomial multiplier needed.

The oriented sum of top simplices of $P$ now maps to a chain whose
boundary is supported on $D$. To check its sign and multiplicity,
send the boundary back to $\partial P$ by the face-barycenter map
above.
Both the original boundary flag and the image of that flag after
mapping back lie in the \textbf{union} of the facets containing $\tau_0$.
This union contracts by straight lines to any point of $\tau_0$.
On subflags the corresponding unions can only shrink. Thus the two
maps are homotopic. Explicitly, extend the homotopy one flag at a
time in order of increasing dimension, filling the boundary of each
flag times an interval in its contractible union. The boundary map
has degree one for the corresponding orientations. The complex $D$
has no $d$-simplices, so equality of top homology classes gives
equality of cycles. Choose the orientation of $z$ accordingly, or
rescale by the sign. This finishes necessity.

The subdivision establishes completeness. To verify a proposed
filling one only needs intersection points for the simplices actually
used, the degree conditions and the coefficient identity. There is
no need to describe the subdivision. Over the rationals, standard
basis selection and minors give polynomial bit lengths relative to
the expanded system and its coefficients. Rational polytopes have
rational intersection witnesses of polynomial bit length by the
same minor bounds on a basic feasible solution.

\subsection{A degree obstruction}

Even a simplex can need degree $d+1$ in this construction. For
barycentric coordinates $x_0,\ldots,x_d$ use the $d+1$ regions where
$x_i$ is a largest coordinate. Give each two identical copies with
vectors $(0,1)$ and $(1,-1)$, and set $b=(1,0)$. The pair always
spans at a point of its region. All response labels have degree one.

Any filling must include a simplex with no facet vertices. To see
this, choose the barycenter $p$ of $P$. A simplex using a facet omits at least one of the $d+1$
types of response region, since all types together meet only at $p$.
It also lies in a subcomplex where all intersections can be mapped
away from $p$, as follows.

On every simplex having a nonempty proper set of response types
take the average of the corresponding vertices of $P$. These
vertices avoid the coordinates forced to zero by its facet indices.
Keep the face-barycenter choice on facet-only simplices. In a flag
omitting a type at its largest simplex, all averages involving
responses have zero in that coordinate. If the flag starts with
facets only, every chosen point lies in an initial facet. Either
way the affine image avoids $p$. This would contradict the boundary
argument for a filling using only simplices missing a type. Apply
this after any evaluation of the polynomial identity. Some coefficient
on a simplex with all $d+1$ types must therefore be nonzero. It
contains $d+1$ nonconstant factors, giving the degree lower bound
in the formal polynomial ring. This bound is specific to the product
requirement in (F2).

\subsection{Independent parameters and quantifier order}

If each column has a product of polytopes as its availability region,
eliminate one parameter polytope at a time. A new column's remaining
region is the intersection of the remaining regions of its required
indices. This stays a product. The theorem holds pointwise in the
other parameters, so iteration is exact. Alternatively, a product
of simple polytopes is simple and can be handled in one step. Shared
parameters must stay shared across every use. For homogeneous weak
tests on a nonnegative vector, normalization to a simplex is valid
when replacing a zero vector by any normalized one can only remove
available columns.

The same construction handles a stronger order of choices. Suppose
the required representation after a parameter is revealed must also
induce a \textbf{fixed linear output chosen before revelation}. Use columns
$(a_i,h_i)$ and ask to span $(b,y)$ with $y$ independent of $x$.
A first attempt would substitute $y$ into a change of basis,
making the new system nonlinear. The next theorem avoids this.

\subsection{All targets at once in finite characteristic}

Over $\mathbb F_p$ put $q$ equal to the smallest power of $p$
at least $d+1$. In particular $q<p(d+1)$. Use $r$ formal variables
$X$ and write $\ell_v=X^Tv$. Use the same boundary columns as in
(F2), replacing $L_i$ by $\ell_{a_i}$ and taking monomials of
degree \textbf{exactly} $q-|J_\sigma|$. Denote the resulting matrix by
$M$. It is independent of the target. Let $T$ be the linear map

\[
 Tv=z\sum_{j=1}^r v_j X_j^q .
\]

Then for every enabled set $S$, with $M_S$ restricted accordingly,

\[
 \bigcap_{x\in P}\operatorname{span}\{a_i:i\in S,\ x\in C_i\}
 =\{v: Tv\in\operatorname{im}M_S\}.                            \tag{F3}
\]

Indeed, the homogeneous target $z\ell_v^q$ equals $Tv$ by Frobenius.
If $v$ fails somewhere, specialize $X$ to a separating functional
equal to one on $v$ and repeat the puncture proof. Conversely, for
$v\ne0$ use the first theorem with target $v$ in adapted coordinates.
Homogenize its polynomial identity to degree $q$ using the homogenizing
variable $\ell_v$. Every term with $j$ response factors acquires a
homogeneous multiplier of degree $q-j$ and keeps the prescribed
factors. Undo the coordinate change. Zero is automatic. This proves
(F3). Equivalently, in the flag proof use $\ell_v$ as the common mass
including on boundary vertices and multiply top chains by
$\ell_v^{q-d-1}$.

There are $\binom{r+q-1}{q}$ monomials of degree $q$. For fixed
dimension and fixed prime the representation has polynomial size.
The matrix $T$ is injective. The whole subspace, its dimension, or
a restriction to an affine family of targets now follows by linear
elimination. For $(b,y)$ one simply imposes $M_S u=T(b,y)$ with
unknowns $u,y$. This preserves the order of choices.

\subsection{A simplex presentation and dimension reduction}

For any compact full-dimensional polytope in its affine hull, take a
simplex of the same dimension containing it. Keep each original
availability set clipped to the original polytope. For each defining
facet give an entire always enabled basis of columns on the \textbf{closed outer halfspace} intersected with the simplex. The test then holds
automatically outside and on the original boundary. In the interior
nothing changed. For each proposed target, success on the interior
extends to the boundary by closedness of the original success set.
This proves the equivalence for all targets, adding at most $r$ columns
per facet and using only $d+1$ simplex facets. For rational data a
bounding box in affine coordinates fits inside a rational simplex.

There is also an exact dimension reduction. Suppose all availability
tests on $P$ use only a linear image $Ax$. Replace $P$ by $AP$ and
use those same tests there. Every point of the image has a preimage
with exactly the same active columns, so both the universal property
and the whole intersection of attainable spaces agree. After this
step the dimension charged is the affine dimension of $AP$. A
projection can have many facets. Charge their description explicitly
if using the simplex construction on that image.

\subsection{Recovering a failure}

A negative span test proves existence of a bad parameter. To recover
one without interpreting an arbitrary dual vector of the expanded
matrix, keep a full-dimensional closed search polytope where the test
fails. Take in turn the hyperplanes used in the region descriptions.
If one cuts the current interior, at least one of its two closed
pieces still fails, since they cover the current polytope. Use the
general polytope version to retain one failing piece. If it does not
cut the interior, keep the current polytope. After all hyperplanes
the interior has a constant set of active indices, and it contains a
failure by closedness of success. Thus any interior point works.
A separating functional for its original columns and the target
certifies the counterexample directly.

Each step adds at most one inequality, so in fixed dimension and over
the rationals this uses only polynomially many tests of polynomial
size. For a finite field the geometry remains rational and only the
span operations change fields. In the switch application one can
include all switch hyperplanes, so the reported interior point is
also a failure of the original predicate.

\clearpage
\section{Cancelling the labels on each face}\label{sec:compact}

We prove Theorem~\ref{th:main} without simplicity or a polyhedral
hypothesis on the response sets. The three steps are boundary
normalization, local cancellation and a compactness argument. None
of them requires general position of the vectors.

\subsection{The facet nerve and the choice of cycle}

Let $D$ be the nerve of the facets of $P$. Work with reduced
chains over $F$ when discussing $H_0$. All simplicial chains below
use one ordered representative per simplex. Subdivision and the
identification with singular homology use the standard conventions
of \cite[Chapter 2]{Hatcher}. We record the maps explicitly.

Choose for every proper nonempty face of $P$ one facet containing
it. This defines a simplicial map $g$ from the barycentric
subdivision of the boundary to $D$. Indeed the smallest face on a
flag is contained in all the chosen facets. Conversely map the
subdivision of $D$ to the boundary by sending each index set to the
barycenter of its common face and extending linearly on flags.
Denote the resulting geometric map by $h$. Every image lies in
at least one facet.

\begin{lemma}\label{lem:face}
The maps $g$ and $h$ are inverse up to homotopy. The same conclusion
holds when $g$ is constructed on the subdivided boundary of a
refinement of the face decomposition, with a containing original
facet chosen for each nonempty boundary cell.
\end{lemma}

\begin{proof}
For $hg$ use as carrier of a boundary flag the union of the facets
containing its smallest cell. This union is star shaped about any
point of that cell. It contains both the original flag and the image
under $hg$. For the latter assertion note that all facets selected
on the flag contain the smallest cell, and $h$ maps their simplex
into their union. Passing to a subflag shrinks the carrier. The
homotopy extends from the boundary of each prism in increasing
order of flag dimension, as in Section~\ref{sec:filling}.

For $gh$ take a flag of nonempty index sets with smallest member
$I$. Its $h$-image lies in the face cut out by $I$. For every point
of that face the active vertices of its $g$-image can be joined to
$I$ to make a simplex. Indeed one may use a flag of cells within
the face and take a point of its smallest cell. Thus the carrier is
the closed star of $I$ in $D$, namely the subcomplex of simplices
whose union with $I$ is a simplex. It is contractible by contraction
to any vertex of $I$. It contains the original flag and behaves
monotonically on subflags. The same prism argument applies.
\end{proof}

It follows that $\widetilde H_{d-1}(D;F)$ has dimension one. Choose
any cycle $z$ with nonzero class, for instance by taking an element
of the kernel of the boundary matrix outside the image of the next
boundary matrix. This uses only the $d$-skeleton of $D$. The choice
can be made before any original labels are supplied. With a
non-simple polytope the facet nerve can contain $d$-simplices, so
different cycles may represent exactly the same class.

\begin{example}[A non-simple vertex]
For a square pyramid the four triangular sides give a tetrahedron
in the facet nerve, since they share the apex. A triangulated
boundary produces a two-cycle there. Adding the boundary of the
tetrahedron to that cycle has no effect on its image in homology.
A certificate that kept only mixed three-simplices and insisted on a
particular two-cycle would have no automatic way of making that
adjustment. Equation~\eqref{eq:inc} includes the pure facet columns.
\end{example}

\subsection{The small system}

A label equal to zero can be removed without changing any local
span. For a construction that retains all original rows and columns
we will simply use zero coefficients on simplices containing such
a label in the completeness proof. Put $X$ for the formal dual
vector and $\ell_i=X(v_i)$, $\ell_b=X(b)$. Work with homogeneous
polynomials in $r$ variables.

\begin{lemma}[Scalar weights]\label{lem:scalar}
Suppose the $C_i$ are polytopes and $b\in U_S$. There are constants
$c_\sigma\in F$, zero on disabled simplices and on those with zero
labels, such that
\begin{equation}\label{eq:scalar}
 \bd\sum_{\sigma} c_\sigma
         \bigg(\prod_{i\in\sigma}\ell_i\bigg)[\sigma]
             =z\ell_b^{\,d+1}.
\end{equation}
\end{lemma}

\begin{proof}
Use the refining subdivision and flag construction of
Section~\ref{sec:filling}, giving every boundary cell the zero-chain
$\ell_b[j]$ for a containing facet $j$. Give every interior cell
$\tau$ the zero-chain $\sum_i q_{\tau i}\ell_i[i]$ where
$\sum q_{\tau i}a_i=b$. Avoid zero labels. The common mass is now
$\ell_b$. The boundary of a degree-$j$ expansion equals $\ell_b$
times the expansion of the boundary, by the alternating deletion
formula. This identity also follows by contracting an exterior
product with the augmentation functional. A repeated vertex gives
zero before and after contraction. The argument is valid in
characteristic two because alternation is imposed in the exterior
algebra.

The image of the fundamental chain therefore has boundary
$\ell_b^{d+1}z_0$, where $z_0$ is the oriented simplicial image of
the boundary under the chosen facet map. Lemma~\ref{lem:face}
shows that $[z_0]$ generates the reduced top homology. Write
$z=\gamma z_0+\bd u$ for a scalar $\gamma\ne0$ and a $d$-chain
$u$ on $D$. Multiply the first filling by $\gamma$ and add
$\ell_b^{d+1}u$. Each added simplex uses only facets and hence has
the required label product.

On any oriented $d$-simplex the common product of its labels factors
out of the coefficient. The remaining scalar is a signed sum of
products of the $q_{\tau i}$ and boundary choices. More explicitly,
for one input flag and one output simplex it is the determinant of
the matrix of the $d+1$ chosen zero-chains on that simplex with
the labels removed. This verifies the claim after summation.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:main} for polytopal regions]
For a ridge $\tau$ with nonzero labels cancel
$\prod_{i\in\tau}\ell_i$ in its component of \eqref{eq:scalar}. The
right hand side is zero for a mixed or original-only ridge. On a
pure facet ridge it becomes $z_\tau\ell_b$. The remaining identity
is linear in the coefficients of $X$ and is exactly
\eqref{eq:inc}. If a label of $\tau$ vanishes then every incident
coefficient $c_\sigma$ was chosen to be zero and $z_\tau=0$, so
the same vector equation holds.

Conversely multiply the evaluation of each vector equation by its
ridge product. This recovers \eqref{eq:scalar} even in the presence
of zero labels. At a failure take a separator normalized on $b$.
The evaluated chain avoids the failure point in the sense of the
puncture proof of Section~\ref{sec:filling}. Its boundary has
nonzero degree there by Lemma~\ref{lem:face}. This is impossible.
\end{proof}

One reason for retaining the polynomial argument is the difference
between a formal identity and its evaluations. Over $\F_2$ the
polynomial $XY(X+Y)$ is nonzero and vanishes at every point of
$\F_2^2$. A proposed proof that divided by the value of a product
at a suitable functional would have to rule out this phenomenon.
The cancellation above takes place in an integral domain, without
choosing such a functional.

\subsection{Compact convex regions and identical nerves}

Given finitely many compact convex subsets of $P$, one can enlarge
them to polytopes in $P$ without creating any new nonempty intersection
in a prescribed finite list of empty intersections. In fact one may
preserve the full nerve, including the fixed facets.

To see this, leave empty sets empty. For an empty intersection of
nonempty compact sets $D_j$ the continuous function
$\max_j\operatorname{dist}(x,D_j)$ has a positive minimum on $P$.
Take a positive tolerance smaller than the minima for all the finitely
many forbidden intersections. If there are no forbidden intersections
any positive tolerance works. For a compact convex set $C$, every
point of $P$ at distance at least that tolerance from $C$ is strictly
separated from $C$ by a hyperplane. For instance use the segment to a
nearest point and a perpendicular bisector. Finitely many such open
outer halfspaces cover the compact set of distant points. Intersecting
their closed complements with $P$ gives the required outer polytope.
Only existence is needed.

If the original spans succeed everywhere, so do the enlarged ones.
Their incidence equations are identical, giving completeness. For
soundness work directly with the original compact sets. The success
locus is closed and the map of the subdivided nerve still exists by
convexity, using any intersection point for each subdivision vertex.
This finishes the proof of Theorem~\ref{th:main}.

\begin{corollary}[Invariance under changes of geometry]
Consider two systems on $d$-polytopes with the same indexed vectors,
the same facet marks and the same intersections through size $d+1$.
For each $S$ their subspaces $U_S$ coincide.
\end{corollary}

\begin{proof}
Choose the same nonzero facet homology class using the common
boundary matrices. For each proposed nonzero $b$ both systems use
identical equations. The zero vector belongs to both subspaces.
\end{proof}

There is also a combinatorial interpretation. For a fixed enabled
set the inclusion-minimal active index sets are determined by this
marked data. To prove it, give every original index scalar label
one and use all filters contained in the enabled set. A subfilter
covers exactly when it hits every active set. Thus the sets
containing some active set are precisely the complements, within
the enabled set, of unsuccessful subfilters. Taking minimal members
recovers the claimed family. This argument says nothing about
recovering all those members efficiently by enumeration.

\subsection{Constructing an ordinary monotone span program}

In one standard convention a monotone span program offers a column
on just one input bit. If a column $c$ needs $k\ge2$ bits, introduce
$k-1$ fresh coordinates $e_1,\ldots,e_{k-1}$ with target zero. Use
the following $k$ columns in order, one for each bit.
\[
        c+e_1,\quad -e_1+e_2,\quad\ldots,\quad
        -e_{k-2}+e_{k-1},\quad -e_{k-1}.
\]
For $k=2$ the list is just $c+e_1,-e_1$. The fresh rows force the
coefficients to coincide, interpreting a missing coefficient as
zero. Hence the old contribution is available if and only if all
required bits are present, except that the zero column has no effect
in either case. Fresh rows are private to each original column.
Always available columns may be retained, or one may quotient the
row space by their span and project the remaining columns and the
target. These changes cost at most a factor $d+1$ in column count.
A repeated external bit need appear only once in a conjunction.

If the span program is used as a certificate with an explicit witness,
one can keep the common coefficient on a present chain of columns.
For a negative certificate a functional annihilating all present
columns and nonzero on the target is sufficient. Both transformations
preserve the field, including its characteristic.

\clearpage
\section{Relative cycles on triangulated domains}\label{sec:relative}

A polytope supplies two useful features. Its boundary has a preferred
homology class, and the fundamental chain has a nonzero coefficient
near every interior point. We separate these roles. On a closed
surface the boundary is empty and we must specify a normalization of
the chain itself. We use chains on finite simplicial complexes and
give the needed carrier construction.

\subsection{A relative setting}

Let $K$ be a finite pure simplicial complex of dimension $d\ge1$.
Purity means that every simplex lies in a $d$-simplex. Let
$B\subseteq K$ be a subcomplex of dimension at most $d-1$, possibly
empty. Assume
\[
 H_d(K,B;F)=F[\gamma],\qquad
 \gamma=\sum_{\dim\tau=d}\gamma_\tau[\tau],\qquad
 \gamma_\tau\ne0\ \text{for all }\tau .
\]
This is a condition on boundary matrices. For example it holds if
each ridge outside $B$ belongs to two facets, the adjacency graph
through those ridges is connected, and there is a coherent choice of
orientation making adjacent facets induce opposite signs. The
coefficients of a relative cycle then propagate across every
adjacency, and the oriented sum realizes a nonzero solution. This
includes connected triangulated orientable manifolds with boundary
when $B$ is the boundary. Over characteristic two the signs disappear.

The response regions are subcomplexes $C_i$ of $K$, with available
vectors $a_i$ as before. Add a finite cover of $B$ by subcomplexes
contained in $B$, called boundary regions, with labels $b$. If $B$
is empty take none. Require every nonempty intersection of these
regions, including intersections mixing the two kinds, to be
\emph{acyclic over $F$}. That is, all its reduced homology groups
over $F$ vanish. We need its reduced homology only up to the dimension
of the chain extensions made below. Convexity plays no role in this
statement. Let $N$ be the nerve and $D$ the induced subcomplex on
the boundary vertices.

\begin{theorem}[Relative normalization]\label{th:relative}
There are scalars $\omega_\sigma$ on $d$-simplices of $N$,
zero on $D$, determined by the subcomplexes and $\gamma$. For a
fixed nonzero target set $v_i=a_i$ on the responses and $v_i=b$
on the boundary. Give each enabled $d$-simplex one scalar
$c_\sigma$. Then $b$ belongs to the active span everywhere on
$|K|$ if and only if these scalars can be chosen to satisfy
\begin{align}
 \sum_{\sigma\supset\tau}[\sigma:\tau]c_\sigma
          v_{\sigma\setminus\tau}&=0
              &&(\dim\tau=d-1,\ \tau\notin D),\label{eq:relative}\\
 \sum_\sigma \omega_\sigma c_\sigma\prod_{i\in\sigma}X(v_i)
        &=X(b)^{d+1} .\label{eq:normalize}
\end{align}
In \eqref{eq:relative} a singleton subscript denotes its one
vertex. The second line is a polynomial identity, giving at most
$\binom{r+d}{d+1}$ scalar equations. The construction of
$\omega_\sigma$ can use chains on the domain itself. The claim
about intersection bits alone in Theorem~\ref{th:main} is specific
to that setting.
\end{theorem}

\subsection{Constructing the normalization}

We use augmented chains, so the boundary of a vertex is one in
degree $-1$. On the barycentric subdivision $\mathrm{sd}\,N$,
send the vertex corresponding to a face $I$ to a single vertex of
the intersection $K_I$. For a flag $I_0\subsetneq\cdots\subsetneq I_j$
use $K_{I_0}$ as carrier. All carriers of subflags are contained in
this carrier. Once the boundary is mapped it is a cycle there and
has an extension as a $j$-chain by acyclicity. The augmentation
ensures the needed zero total for a boundary in degree zero.
The resulting chain map $h$ sends the subdivision of $D$ into $B$.

Write $s_N$ for the usual subdivision operator obtained by summing
oriented flags of full length in each simplex. Along each internal
ridge the two contributions cancel, and the exterior ridges induce
the subdivision of the boundary. Thus $s_N$ is a chain map.
The composite $H=h s_N$ is defined on $N$ itself. On a simplex
$I$ its value is supported on $\bigcup_{i\in I} K_{\{i\}}$, a
property we use even when the intersection is much smaller than
that union.

Fix a $d$-simplex $\tau_*$ of $K$. Let
$\omega_\sigma$ be the coefficient of $[\tau_*]$ in $H[\sigma]$,
divided by $\gamma_{\tau_*}$. This gives the desired linear
functional on chains of the nerve. Indeed, for every relative
cycle $c$ its image $Hc$ is a relative cycle. As $K$ has no
$(d+1)$-simplices and $B$ no $d$-simplices, equality of relative
classes in this degree is equality of chains. Consequently
\[
 Hc=\left(\sum_\sigma\omega_\sigma c_\sigma\right)\gamma .
\]
This identity holds as well with polynomial coefficients by expanding
in monomials.

\subsection{The identity carried by a cell}

For a nonempty simplex $\tau$ of $K$ let $E_\tau$ be the union of
all regions containing $\tau$. Include boundary regions when
$\tau\subseteq B$. In the completeness argument each $E_\tau$ is
nonempty. It is acyclic, since all members of its defining family
contain $\tau$ and every nonempty subintersection is acyclic.
Here is a direct justification. Induct on the number of sets.
The last set and the union of the others are acyclic, and their
intersection is a union of fewer subcomplexes with the same
hypothesis. The reduced Mayer--Vietoris sequence gives vanishing
for the whole union. For subcomplexes the sequence follows from
the short exact sequence of augmented chains in which a common
simplex maps to the pair of copies with opposite signs and the next
map adds. All the intersections in this argument are nonempty.

For $\tau\subseteq B$ use instead the union of only the boundary
regions containing $\tau$. This is acyclic by the same argument.
A small issue is that a boundary subface of an interior simplex
can have a smaller allowed union. For the flag argument one needs
the carrier of a subflag to lie in the carrier of the flag itself.
We make the choice on \emph{flags} as follows. For a flag with
smallest simplex $\tau$ use the full $E_\tau$ unless the entire
flag lies in $B$, when we use the boundary-only union. A subflag
can only enlarge the smallest simplex and can only gain the
boundary-only restriction. Thus carriers are nested.

There is a second issue. The geometric simplex traced by a flag
of $K$ must be in its carrier too. Let $\nu$ be its largest simplex.
In the interior case a region containing $\nu$ exists by success
at a point of its relative interior. If $\nu$ lies in $B$ the same
argument uses the boundary cover. This region contains all of the
flag and belongs to its carrier. Here it matters that the regions
are subcomplexes of the given triangulation.

\begin{proof}[Proof of Theorem~\ref{th:relative}]
First assume the equations hold. A failure persists on an open
subset of $|K|$ by closedness of success. Purity lets us take a
failure point in the relative interior of some top simplex
$\tau_0$. Choose a functional equal to one on $b$ and zero on the
available vectors there. On specializing $X$ to this functional,
the coefficients $c_\sigma\prod_{i\in\sigma}X(v_i)$ give a relative
cycle by \eqref{eq:relative}. Its image under $H$ is $\gamma$ by
\eqref{eq:normalize}. Every surviving region misses the failure
point, so the support property of $H$ prevents its image from
involving $\tau_0$. This contradicts $\gamma_{\tau_0}\ne0$.

For the other direction use the homogeneous flag construction
of Lemma~\ref{lem:scalar} on $K$. Denote its degree-$j$ map from
chains of $\mathrm{sd}\,K$ to chains of $N$ by $T_j$.
Then $\bd T_j=X(b)T_{j-1}\bd$. To compare $HT$ with a chain map,
work temporarily in the field of fractions $F(X)$ and put
\[
  \widetilde T_j=X(b)^{-j-1}T_j .
\]
This is an augmented chain map of pairs. Compare
$H\widetilde T$ with a simplicial approximation of the identity
sending a subdivision vertex to the last vertex of its simplex
in a fixed ordering. Both are supported on the flag carriers just
described. For the first map this follows because every chosen
region contains the smallest simplex, and in a boundary flag each
chosen region is a boundary region.

Two augmented maps supported on these carriers are chain homotopic
as maps of pairs. In degree zero fill their difference in the
carrier. In degree $j$, subtract from the difference the homotopy
already applied to the boundary. The result is a cycle by the
lower-dimensional identity. Fill it in the current acyclic carrier,
which lies in $B$ when necessary. This constructs the homotopy
inductively. Extending scalars to $F(X)$ preserves the required
acyclicity by row reduction.

The last-vertex map composed with subdivision has degree one on
each simplex. In the subdivision sum only the flag introducing the
vertices in increasing order has pairwise different last vertices.
It contributes the original oriented simplex. Hence
$H\widetilde T_d s_K\gamma=\gamma$ as relative top chains, and so
also as ordinary top chains. Multiplication by $X(b)^{d+1}$ gives
\eqref{eq:normalize} for the coefficients of $T_ds_K\gamma$.
This polynomial identity descends from the field of fractions by
injectivity. The boundary is supported on $D$, and cancellation on
the other ridges gives \eqref{eq:relative} exactly as before.
\end{proof}

\subsection{Variants, size and examples}

In the closed case $B=\varnothing$ the sole inhomogeneous condition
is \eqref{eq:normalize}. For instance triangulate a circle by a
polygon and take its closed sides as regions. Number the sides
cyclically, taking at least four. The nerve is another cycle and
one may take $H$ to run once around the original polygon. With
scalar label one the ridge equations force all oriented edge
coefficients to coincide. Normalization forces that common scalar
to be one, so disabling any side destroys the certificate.
A zero-boundary condition on its own would accept every instance.

The same proof gives a version when the relative cycle space has
higher dimension. Specify a relative cycle $\gamma$ meeting every
top simplex with nonzero coefficient. Instead of a single
normalization require the full top-chain identity
\[
 H\sum_\sigma c_\sigma\left(\prod_{i\in\sigma} X(v_i)\right)
                  [\sigma]=X(b)^{d+1}\gamma .
\]
In fact one may dispense with a single cycle of full support.
Take a list of relative cycles whose supports together cover all
top simplices. Request the same identity separately for each cycle,
with separate unknowns and a common filter. For a failing top simplex
choose one cycle meeting it. Conversely apply the normalized chain
map to each cycle. This formulation is useful over small fields
when a linear combination might vanish on some simplex.

With the complete triangulation given, computing the map $h$ through
dimension $d$ uses a linear solve per relevant flag. There are at most
$(d+1)!$ maximal flags in each simplex of dimension at most $d$,
and all their faces can be included at a factor $2^{d+1}$.
It suffices to generate flags inside the $d$-skeleton, even when
the full nerve has larger dimension. For fixed $d$ this is polynomial
in the explicit data. Over $\Q$ one can choose one fixed rational
right inverse on the image of each carrier boundary matrix, by
using a nonsingular minor. Denominators in compositions of depth at
most $d$ divide a product of at most $d$ powers of a common multiple
of those minors. The bit length of the product of all chosen
denominators is polynomial, and the number of additions per level
is polynomial. This yields polynomial bit length for fixed $d$.

Acyclicity is a real restriction on the refined claim about filling
through the nerve. For instance two arcs covering a circle can
intersect in two disconnected arcs. Their nerve is an interval,
whose one-cycles are zero. An unrestricted claim that any subcomplex
cover could represent a circle's fundamental cycle on its nerve
would already fail on this example.

\section{Small witnesses and the information required}\label{sec:variants}

\subsection{Recovering an obstruction using only the nerve}

The geometric bisection in Section~\ref{sec:filling} produces a point
when the inequalities are known. In the intersection model a point
may have no representation in the input. There is still an exact
notion of a bad observation. It is an active index set together with
a proof that it occurs and that the target cannot be recovered on it.

\begin{theorem}[Filtering failures]\label{th:filter}
Assume a fixed-target test has failed and the data of
Theorem~\ref{th:main} are available. At most $|S|$ further tests on
the same marked nerve suffice to recover an inclusion-minimal
realized active set $J$ of enabled indices and a functional $\lambda$
with
\[
       \lambda b=1,\qquad \lambda a_j=0\quad(j\in J).
\]
Every parameter with active set $J$ is bad. Moreover, a relatively
open nonempty set of parameters has this active set.
\end{theorem}

\begin{proof}
Let $E$ be the set of indices at which we have replaced the original
label by the target $b$, starting with $E=\varnothing$. Any parameter
meeting a region of $E$ now succeeds. Elsewhere nothing has changed.
Thus failure for the modified labels is equivalent to existence of
an original failure avoiding every region in $E$.

Process the enabled indices in any order. Temporarily make the same
replacement for the next index $i$. Retain it precisely if the
modified problem still fails somewhere. At termination there exists
an original failure avoiding all regions of the final $E$. At every
such failure each index outside $E$ is active, since omitting it
would already have witnessed failure at the step when it was tried.
Consequently $J=S\setminus E$ is the active set on all those
failures. If any parameter had a strictly smaller active subset of
$J$, it too would be a failure avoiding $E$. This contradicts the
previous conclusion.

The complement of the union of $C_i$ for $i\in E$ is relatively
open and nonempty. Every parameter in it has active set contained in
$J$, hence exactly $J$ by minimality. Linear separation of the
original column span on $J$ completes the proof.
\end{proof}

This procedure gives explicit certificates usable by a verifier having
only the original intersection answers. A negative test at the final
$E$ certifies avoidability. To verify that every $j\in J$ is forced
one may include positive tests for $E\cup\{j\}$. A final separator
in the original space certifies failure on $J$. The positive tests
can use the small incidence matrices. A negative test uses a row
functional annihilating the available columns and taking value one on
the right hand side. All these statements are identities in $F$.

If only a failing region is wanted, the positive tests can be omitted.
Given the avoidability certificate and the separator on $J$, the
complement of the named union consists of failures, even if the
verifier has no proof of minimality. This distinction is useful when
the physical interpretation of a failure is the simultaneous absence
of a few sensors.

\subsection{Adaptive recovery of the whole space}

\begin{corollary}\label{cor:recover}
For any field $F$, $U_S$ is the intersection of the active spans at
at most $r$ realized active sets, which can be found using at most
$r(|S|+1)$ fixed-target incidence tests. The intersection of an empty
list is $V$.
\end{corollary}

\begin{proof}
Maintain a lower space $L\subseteq U_S$ and an upper space
$U\supseteq U_S$, initially zero and $V$. While $L\ne U$, take
$b\in U\setminus L$. A positive test appends $b$ to $L$. A negative
test uses Theorem~\ref{th:filter} and intersects $U$ with the
corresponding active span. The new upper space excludes $b$. Each
step decreases $\dim U-\dim L$ by at least one. The final upper
space has exactly the required description.
\end{proof}

Over $\Q$ there is a polynomial bit implementation for fixed $d$.
Keep the upper space by listing the original active sets obtained to
date. Recompute a basis by projecting the solutions of simultaneous
linear equations for membership in their spans. A candidate outside
$L$ may always be chosen from this basis. Thus every new target
comes from minors of a system built from the \emph{original} labels.
This avoids a recurrence in which coefficients from a long sequence
of basis changes could appear to grow without control. Ordinary
elimination with pivoting, or fraction-free elimination, has
polynomial bit cost here. A determinant of order $a$ with integer
entries of at most $l$ bits has at most
$O(a(l+\log(a+1)))$ bits by expansion. Clearing denominators first
costs at most their total bit length. These estimates also bound
certificates at every iteration.

A fixed affine output constraint is now easy for a specified filter.
For columns $(a_i,h_i)$ compute the universal space once, intersect
it with the affine subspace of vectors $(b,y)$, and project to $y$.
The resulting set gives \emph{all} fixed outputs compatible with
arbitrary later changes of the coefficients. The adaptive procedure
uses the specified filter throughout. It does not by itself construct
a single matrix valid for every future filter.

\subsection{Why one cannot omit the largest intersections}

The polynomial degree obstruction in Section~\ref{sec:filling}
concerns a certificate format. There is also an information lower
bound independent of that format.

\begin{proposition}
For each $d\ge1$, even the scalar coverage question on a simplex
is undetermined by all intersection bits on subfamilies of size
at most $d$, counting the marked facets.
\end{proposition}

\begin{proof}
Use barycentric coordinates $x_0,\ldots,x_d$. Take one region
$C_i=\{x_i\ge c\}$ for each coordinate, and mark the facets
$x_i=0$. Compare
\[
      c=\frac1{d+1}\qquad\text{and}\qquad
      \frac1{d+1}<c'<\frac1d .
\]
The first family covers and the second misses the center. In any
test of size at most $d$, demanding a marked zero and a positive
lower bound on the same coordinate is inconsistent in both
families. Otherwise assign the requested positive lower bounds,
whose sum is at most $dc'<1$, and put the remainder into any
coordinate not fixed to zero. There is at least one such coordinate
and it may already have a lower bound. All tests give identical
answers.
\end{proof}

This does not imply that all $\binom{m+f}{d+1}$ bits have to be
queried on each input. It rules out a uniform restriction to smaller
orders. In the example the distinction is already made by the
intersection of the $d+1$ response sets with each other.

\subsection{What the explicit arrangement buys}

Suppose the $m$ regions are given by a total of $h$ affine
inequalities in the affine hull of $P$. Ignore constant inequalities
after deciding their truth. The open full-dimensional chambers cut
out inside $P$ have constant active sets independent of the filter.
The number of such chambers is at most
\[
                     \sum_{j=0}^d\binom hj .
\]
Indeed when inserting a hyperplane, the chambers split by it give
distinct chambers on that hyperplane in dimension $d-1$. Induction
with the empty-arrangement case proves the bound, allowing parallel
or coincident planes. The chambers are dense in union. For each fixed
target success is closed, hence it suffices to test one point in
every chamber. A block diagonal sum of the resulting systems accepts
a target copied into every block, simultaneously for all filters.
For rational inequalities one can enumerate these chambers
incrementally by retaining the nonempty strict systems. Maximizing a
common slack variable capped at one tests strict feasibility inside
the relative interior. This costs polynomial time for fixed dimension
by elementary vertex enumeration with the slack variable.

This comparison shows why it is important to specify the input model.
A rational polytope in the plane may be supplied with an arbitrarily
long list of genuine sides. Replacing it by a query for intersections
can transfer work to the oracle. The incidence theorem separates the
number of calls from their individual costs. It never promises to
read the long list in time independent of its length.

\clearpage
\section{An all-target matrix and its field of definition}\label{sec:char}

We now make the output of the filling calculation available for
further elimination. The emphasis is on a \emph{single} representation
of a subspace for all settings of the external filter.

\subsection{Cancelling homogeneous coefficients}

Use the notation of Theorem~\ref{th:main}. Fix $q\ge d+1$ and let
$R_j$ denote the degree-$j$ homogeneous polynomials on the dual of
$V$, with $R_0=F$. Put $J_\sigma$ equal to the original indices in
$\sigma$ and write $j_\sigma=|J_\sigma|$. An unknown on a top
simplex is now $u_\sigma\in R_{q-j_\sigma}$. For a ridge $\tau$
use the component space $R_{q-j_\tau}$. Define a linear map
$\mathcal M_q$ with row $\tau$ given by
\[
 (\mathcal M_q u)_\tau=\sum_{\sigma\supset\tau}
        [\sigma:\tau]\,h_{\sigma\setminus\tau}\, u_\sigma ,
 \qquad
 h_i=\begin{cases}
     X(a_i)&i\text{ an original index},\\
     1&i\text{ a facet}.
 \end{cases}
\]
The particular monomial coordinates in each summand are immaterial.
Write $Z(w)$ for the vector having components $z_\tau w$ on pure
facet ridges and zero elsewhere, for $w\in R_q$.
Restrict $\mathcal M_q$ to enabled summands when writing
$\mathcal M_{q,S}$.

\begin{theorem}[Pure powers]\label{th:powers}
Over any field,
\[
     v\in U_S\quad\Longleftrightarrow\quad
     Z\big(X(v)^q\big)\in\im\mathcal M_{q,S}.
\]
The matrix is independent of $v$. On a simplex $\sigma$ use
$\binom{r+q-j_\sigma-1}{q-j_\sigma}$ scalar columns, and on a ridge
$\tau$ use $\binom{r+q-j_\tau-1}{q-j_\tau}$ scalar rows.
\end{theorem}

\begin{proof}
The zero target is immediate. Otherwise apply the incidence
theorem with target $v$ and put
$u_\sigma=c_\sigma X(v)^{q-j_\sigma}$. Apply the formal row $X$
to the equation on $\tau$ and multiply by $X(v)^{q-j_\tau-1}$.
The terms in which the dropped vertex is a facet supply the extra
factor $X(v)$. This gives exactly the displayed system.

In the reverse direction multiply row $\tau$ by the product of
the $X(a_i)$ for $i\in J_\tau$. This gives a filling with boundary
$zX(v)^q$. A functional normalized on $v$ and annihilating the usable
columns at a failure would specialize it to an impossible filling
of $z$, by the puncture proof. The sizes count monomials in the
respective spaces.
\end{proof}

The homogenized all-target construction in (F3) can also be used.
Its right hand side is the same. The new construction stores fewer
rows on mixed ridges and its matrix entries, in monomial bases, are
zero, signs or signed input coefficients. In particular generation
of a coefficient list does not require expanding a product of many
symbolic polynomials.

\subsection{Frobenius and descent}

Suppose $F$ has characteristic $p>0$ and choose the least power
$q$ of $p$ at least $d+1$. With respect to a fixed basis of $V$
write $v^{[q]}$ for coordinatewise powering. Put
\[
       T(v)=Z\bigg(\sum_{i=1}^r v_i X_i^q\bigg).
\]
This is an injective $F$-linear map, since $z\ne0$ and the pure
monomials are linearly independent. By the binomial theorem the
system of Theorem~\ref{th:powers} has right hand side $T(v^{[q]})$.
Over a perfect field apply inverse Frobenius to every scalar of the
system in monomial coordinates. The entries of $T$ lie in the prime
field if we choose $z$ there. The result has right hand side $T(v)$,
and its unknowns are still arbitrary scalars. This proves a
filter-independent all-target representation over every perfect
field of positive characteristic. In a finite field, inverse
Frobenius is a known power of Frobenius.

It is important to separate two possible imperfect-field claims.
Frobenius need not act surjectively on the original coefficient
field. An equation $a=u^p$ over $\F_p(t)$ with $a=t$ illustrates
the difficulty. Nevertheless a finite input permits the following
descent.

\begin{proposition}[Imperfect fields]
Let $E=F(a^{1/q}:a\text{ an entry of }\mathcal M_q)$ in a fixed
algebraic closure, with $z$ chosen over the prime field.
There is an all-target representation over $F$ using at most
$[E:F]$ times the displayed row and column counts. The extension
degree is finite but need not be bounded just in terms of $p,d$.
\end{proposition}

\begin{proof}
For a given $v$ consistency of a linear system over $F$ is equivalent
to consistency over the algebraic closure by equality of ranks
before and after adjoining its right hand side. Over that closure
one can apply the inverse $q$-power automorphism. The resulting
system with target $T(v)$ has entries in $E$, so by the same rank
argument it can be solved over $E$ whenever consistent. Choose a
basis of $E/F$ containing one, expand each equation over that basis
and replace each scalar unknown by its coordinates. A disabled
unknown disables all its coordinates. The target has nonzero entries
only in the coordinate of one. The extension is generated by
finitely many elements of degree at most $q$ each.
\end{proof}

The last statement is a dimension bound. To construct its matrices
one must have the multiplication tables in a basis of the extension.
Over a rational function field in $t$ independent variables over a
perfect ground field, adjoining their $q$th roots suffices. The
products of the roots to powers between zero and $q-1$ span that
extension, giving an upper bound $q^t$. To see spanning directly,
reduce powers in a polynomial expression. The resulting finite
dimensional subalgebra is a field since multiplication by a nonzero
element is injective and hence surjective. Applying the $q$th
power to a rational expression in the roots raises coefficients
to their $q$th powers and returns an expression in the original
variables. Perfectness supplies every required coefficient root.

\subsection{Combining tests by degree}

Define an ideal of $F[X_1,\ldots,X_r]$ as follows. For every enabled
$d$-simplex use its original-index product
$h_\sigma=\prod_{i\in J_\sigma}X(a_i)$. Put
\[
 I_S=\{w:\ zw\in
      \sum_{\sigma\ {\rm enabled}}F[X_1,\ldots,X_r]\,
                                      h_\sigma\bd[\sigma]\}.
\]
It is a homogeneous ideal by taking homogeneous components.
If $W\subseteq V$, let $(W)$ denote the ideal generated by its
linear forms $X(v)$ for $v\in W$.

\begin{theorem}[The degree window]\label{th:ideal}
For any field there are inclusions
\[
      (U_S)^{d+1}\ \subseteq\ I_S\
          \subseteq\ \bigcap_{x\in P}(W_S(x)).
\]
In particular $v\in U_S$ precisely when some positive power of
$X(v)$ belongs to $I_S$, and the uniform exponent $d+1$ suffices.
\end{theorem}

\begin{proof}
For the right inclusion fix $x$. There is a relative interior
point $x'$ of $P$ near $x$ meeting no enabled region that misses
$x$, because the family is finite and closed. Reduce a proposed
identity modulo $(W_S(x))$. The quotient is a polynomial ring
over $F$, as seen in a basis extending one of $W_S(x)$. Every
simplex with a response active at $x'$ disappears. If the image
of $w$ were nonzero, division in the fraction field of the quotient
would fill $z$ on a nerve missing $x'$, a contradiction. This
argument works over finite fields without equating formal polynomials
with functions.

For the left inclusion it suffices to produce a filling with target
$z\prod_{j=0}^d X(v_j)$ for arbitrary $v_j\in U_S$. Vanishing factors
are trivial. Use a common subdivision and at each interior cell
$\tau$ choose a representation of $v_{\dim\tau}$, setting the
boundary-cell mass to $X(v_{\dim\tau})$ on a chosen containing facet.
In a top flag the masses now depend on position. In its oriented
boundary the term deleting the cell of dimension $k$ has multiplier
$X(v_k)$. Every internal ridge occurs twice, with opposite signs
and the same missing dimension. All remaining factors agree since
the two flags agree there. The terms therefore cancel. A boundary
ridge misses dimension $d$, and all its remaining cells are boundary
cells. The full product multiplies the chosen facet cycle. Adjust
the cycle by a pure facet filling as in Lemma~\ref{lem:scalar}.
The original-index product divides every coefficient, proving
membership. Compact convex regions may first be enlarged preserving
the nerve. Enlargement retains all the proposed $v_j$ at every point.
Finally, $X(v)$ outside some $(W_S(x))$ has no positive power there
by the polynomial-ring quotient.
\end{proof}

The mixed-product assertion does not require division by a factorial.
Even knowing all pure powers does not justify polarization by
division in small characteristic. Assigning different masses to
different flag dimensions avoids that issue.

The right inclusion may be strict even on linear forms. In the
degree obstruction of Section~\ref{sec:filling}, a filling with
a nonzero homogeneous target of degree below $d+1$ cannot use a
simplex carrying all response types. Indeed its product has degree
$d+1$, and one can project the identity to the degree of the target.
Over the fraction field, division by that target then contradicts
the same missing-type argument. Yet $b$ is available everywhere.
Thus the degree bound for pure powers is sharp in this ideal
formulation as well.

\clearpage
\section{Independent parameters and sequential commitments}\label{sec:interfaces}
A parameter used at several places must have one value. Independent
parameters allow a different simplification. Dualize a failed
existence claim \textbf{before} cutting a network apart. Each part then
reports which boundary values a single local obstruction can realize.
Even when there are many real parameters in total, one can apply the
polynomial filling separately at each part.

\subsection{An exact transfer for linear relations}

Let a tree have a finite-dimensional vector space $V_v$ at each
vertex over $\mathbb F_p$, and a shared space $W_e$ at each edge.
An edge carries one vector $y_e\in W_e$ used by both endpoints.
At vertex $v$ require

\[
 b_v=\sum_{e\ni v} A_{ve} y_e+
      \sum_{i:\ x_v\in C_{vi}} a_{vi} u_{vi} .                 \tag{I1}
\]

Here $A_{ve}:W_e\to V_v$ are fixed linear maps, $a_{vi},b_v\in V_v$,
and the $u_{vi}$ are freely chosen scalars. Local uncertainty
$x_v$ ranges independently over a simple polytope $P_v$, with closed
polytopes $C_{vi}\subseteq P_v$. The question is whether \textbf{every}
joint parameter choice admits a simultaneous solution, with all
unknowns chosen after revelation. Spaces of dimension zero are allowed.

\textbf{Theorem.} Root the tree arbitrarily. One exact message per nonroot
vertex is a subset of $W_e^*\times\mathbb F_p$ on its parent edge.
For fixed $p$, bounded local parameter dimension, and bounded sum of
incident edge dimensions at each vertex, the universal question
reduces to a polynomial amount of ordinary linear algebra and local
polytope intersections of bounded order. The number of parameters,
number of pieces and dimensions of $V_v$ may all grow.

To prove this, fix the parameters temporarily. Inconsistency is
equivalent to the existence of functionals $\lambda_v\in V_v^*$ with

\[
\begin{aligned}
 \lambda_v a_{vi}&=0 &&(x_v\in C_{vi}),\\
 \lambda_v A_{ve}+\lambda_w A_{we}&=0 &&(e=vw),\\
 \sum_v\lambda_v b_v&=1 .
\end{aligned}                                                   \tag{I2}
\]

These equations express a functional annihilating all available
columns, scaled to be one on the global target. Such a functional
exists outside any linear subspace by extending a basis. Failure of
the universal claim thus quantifies both the parameters and these
functionals existentially.

A message contains every pair $(\eta,t)$ realizable inside the
subtree, imposing the first two lines internally, with
$\eta=\lambda_v A_{ve}$ on the parent edge and with the sum of the
target evaluations there equal to $t$. At a vertex choose one pair
$(\eta_j,t_j)$ per child edge and a proposed outgoing pair. Ask whether
there are a local parameter and a functional annihilating its active
columns and satisfying

\[
 \lambda_v A_{ve}=\eta,\qquad
 \lambda_v A_{ve_j}=-\eta_j,\qquad
 \lambda_v b_v=t-\sum_j t_j .
\]

Omit the first equation at the root and set $t=1$ there. An affirmative
root answer is exactly a counterexample. The induction in both
directions uses the independence of the parameter sets on distinct
subtrees. If the same external event selects two local states, this
independence must be proved or the event kept in the interface.

\subsection{Discharging the continuous question}

Write all scalar equations for the local functional as
$\lambda_v d_j=c_j$. In $V_v\oplus\mathbb F_p$ add always available
columns $(d_j,-c_j)$ to the columns $(a_{vi},0)$ with their original
regions. There exists a parameter and a functional meeting the
requirements precisely when the universal test of Section~\ref{sec:filling} for target $(0,1)$ \textbf{fails}. Indeed any
separating functional normalized on the last coordinate has the
form $(\lambda_v,1)$. This accounts for all the signs in the test.

If $s_v=\sum_{e\ni v}\dim W_e$, there are at most $p^{s_v}$ choices
of all boundary functionals. For each choice aggregate all allowed
child totals by successive addition of subsets of $\mathbb F_p$.
Only the required local value of $\lambda_v b_v$ matters, so at most
$p^{s_v+1}$ filling tests suffice per vertex. This proves the bound
even with many zero-dimensional edges. One can pin a boundary choice
at the root for a failed claim and then recover compatible descendants.
Local failures have ordinary witnesses consisting of a parameter and a
functional. For rational polytopes a point in an open failing chamber
can be chosen rationally by maximizing common slack in the defining
strict inequalities. For successful instances and supplied parameters,
the original linear system recovers the choices.

There is a useful version without a preferred tree. Put each group
of uncertainty and its rows at a vertex. Introduce copies of shared
unknowns and impose equality along connecting paths. Alternatively,
on a cut send partial contributions to the annihilation equations
of columns crossing that cut. Only the dimension of the space of
possible contributions need be charged. For example a bundle of
shared columns with an endpoint map of rank $k$ on one side sends a
vector in a $k$-dimensional space on that side, regardless of the
number of columns. Use coordinates in an image basis and impose
the edge equation in the original dual space. For internal vertices
used only to add partial contributions, (I1) can express ordinary
vector addition by fixed linear equations.

\subsection{What premature elimination loses}

In a plane with basis $e_1,e_2$ take the target $e_1$ and an always
available column $e_2$. One uncertain piece offers $e_1$ on the
left closed half of an interval and $e_1+e_2$ on the right closed
half. The piece's intersection of attainable spaces is zero, yet
the combined system always spans $e_1$. Requiring the uncertain
piece to deliver a fixed vector would give the wrong answer.

Over the binary field, even recording the linear span of all possible
annihilators can be wrong. If an uncertain piece offers $e_1$ or
$e_2$ on the two halves, its possible annihilators form the union
of the two coordinate axes. An always available column $e_1+e_2$
leaves just zero in that union. Passing the span would retain the
functional $(1,1)$, a spurious obstruction for target $e_1$.

\subsection{Coding interpretation and a different order of play}

Let a message be a vector $z$ over a prime field. A sensor of type
$a_i$ reveals $a_i^T z$ only on its region. Exact recovery of $b^T z$
for all messages at a fixed parameter is equivalent to the span
test. If it fails, a separating functional gives two messages with
identical readings and different answers. This also excludes nonlinear
decoders. Thus (I1) applies to recovery in a distributed code with
local sensors and permanent shared measurements. Such a measurement
on endpoints $v,w$ gives a column supported on both, and its decoding
coefficient is the common $y_e$. Multiple such measurements are put
in one edge space. The tree theorem permits arbitrarily many independent
real sensor conditions across the network.

Suppose instead that a first set of coefficients must be chosen
before some of the sensor conditions are known. A different reduction
is needed. Here is an exact rule for any fixed number of stages.
Let $x_j$ be revealed in order in independent simple polytopes.
After stage $j$ one may contribute an arbitrary vector in $U_j$,
the span of a fixed list of columns available on products of closed
regions of $x_1,\ldots,x_j$. Stage zero has no revealed parameters.
The goal is to sum the contributions to $b$ on \textbf{every} play.
Choices may depend only on the revealed history.

The subspace $R_j$ of demands still servable just after revelation
$j$, before contributing at that stage, satisfies

\[
 R_s=U_s,\qquad
 R_j=U_j+\bigcap_{x_{j+1}}R_{j+1} .
\]

Indeed one fixed current contribution must leave a residual servable
for every next revelation. This proves the recursion in both directions,
with a policy obtained by retaining a decomposition of each residual.

Represent a subspace depending on the current history as
$\{v:Tv\in\operatorname{im}M\}$ with fixed linear $T$ and columns of
$M$ guarded by products of remaining regions. Initially use $T=I$.
Eliminate the last parameter by the all-target construction (F3) in Section~\ref{sec:filling}. If its embedding is $T'$, the new left map is $T'T$.
To add $U_j$, append the columns of $U_j$ mapped by this new left
map, with their original guards. This gives the required representation
at the preceding stage. For fixed prime, bounded stage dimensions and
fixed number of stages the compounded size is polynomial. The formula
makes no such promise with growing stage count. It allows a genuine commitment before later revelations.

\section{Intrinsic interfaces for shared unknowns}\label{sec:algebra}

We sharpen the network argument when the equations are specified
directly, without an edge space for each interaction. A shared
unknown can have support on arbitrarily many groups of rows. We
measure the dimension of what the two sides of a cut can cancel.

\subsection{A cut formula}

Let $E$ and $V_i$ be finite-dimensional spaces over a finite field
$F$ of cardinality $q_0$. One vector $y\in E$ is shared by all rows.
The equations at site $i$ are
\begin{equation}\label{eq:shared}
             b_i-A_i y\in W_i(x_i),\qquad A_i:E\to V_i .
\end{equation}
The $W_i(x_i)$ are availability spans on independent real
polytopes, with the assumptions of Theorem~\ref{th:main}. Use a
rooted binary tree on the sites, a node being identified with its
descendant set $S$. For its complement $\bar S$ put
\[
  U(S)=\sum_{i\in S}\im A_i^*\subseteq E^*,\qquad
  D(S)=U(S)\cap U(\bar S),\qquad k(S)=\dim D(S).
\]
All $U$ and $D$ in this section refer to this fixed incidence data.

\begin{theorem}\label{th:message}
The universal feasibility of \eqref{eq:shared} can be decided with
at most $q_0^{k(\{i\})+1}$ incidence tests at leaf $i$ and at most
$q_0^{k(C)+k(J)+2}$ pair combinations at a node with children
$C,J$. Each combination needs polynomial work in the dimensions
of the input spaces. For a fixed finite field and bounded parameter
dimension at each site, logarithmic $k(S)$ on the supplied tree
suffices for polynomial size relative to the system and its local
intersection data.
\end{theorem}

\begin{proof}
For a fixed realization a failure is a family of functionals with
\[
   \lambda_i W_i(x_i)=0,\qquad
   \sum_i A_i^*\lambda_i=0,\qquad
   \sum_i\lambda_i b_i=1 .
\]
On a subtree record each attainable pair
\[
 (z,t)=\left(\sum_{i\in S}A_i^*\lambda_i,\
             \sum_{i\in S}\lambda_i b_i\right)
                  \in D(S)\times F.
\]
Requiring $z\in U(\bar S)$ is safe since every global obstruction
has $-z$ contributed by the outside. For a leaf the equations
$A_i^*\lambda_i=z$ and $\lambda_i b_i=t$ are prescriptions on a
single functional. Apply the normalized separator test from
Section~\ref{sec:interfaces} over $F$. It applies to every field,
with the finiteness assumption used only to bound the enumeration.

At a join add the two pairs and discard sums outside the parent
space. The local witnesses combine because the two sets of
parameters are independent. Conversely, if a subtree realizes
$(z,t)$ with $z\in D(S)$, its contribution on $C$ is in
$U(C)$ and also in $U(\bar S)+U(J)=U(\bar C)$, since it is the
difference between $z$ and the contribution on $J$. Thus no child
needed for a retained pair was pruned. This proves exactness at
every node. At the root the question is whether $(0,1)$ occurs.
\end{proof}

The dimension has the expression
\[
       k(S)=\dim U(S)+\dim U(\bar S)-\dim U(I)
\]
where $I$ is the set of all sites. It is symmetric and submodular.
For the latter assertion use $U(S\cap T)\subseteq U(S)\cap U(T)$
and $U(S\cup T)=U(S)+U(T)$ and apply the dimension formula first
to $S,T$, then to their complements. This is the linear connectivity
function also encountered in tree realizations of codes
\cite{Kashyap}. It depends on row interactions, independently of the
dimensions of the changing subspaces inside a site.

\begin{example}
Take sites in a line. Give each its own private block of shared
unknowns, allow an additional variable for each consecutive pair
of sites, and add $a$ global variables visible to every site.
Regardless of the local maps, a prefix cut has $k(S)\le a+1$.
Indeed a functional contributed on both sides vanishes on all
private blocks and on pair variables confined to one side. A
single-site cut has $k(S)\le a+2$. A tree that joins sites in
order therefore allows the number and dimension of private blocks
to grow independently of these bounds.
\end{example}

\subsection{Testing a fixed demand before or after sharing}

The distinction between an output and a shared observation is
particularly visible in \eqref{eq:shared}. If $y$ must be chosen
before \emph{all} parameters, the condition becomes
\[
      \exists y\in E\quad
        b_i-A_i y\in\bigcap_{x_i}W_i(x_i)\quad\text{for every }i.
\]
No tree bound is needed in this order. Corollary~\ref{cor:recover}
finds the right spaces at all sites, after which one system tests
their compatibility. If $y$ can be chosen last, making this same
replacement would commit to an answer too early.

An intermediate case also has a direct interpretation. Suppose the
sites form groups, each with an independent vector $u_g$ used only
inside that group. Choose $y$ first, reveal all parameters and then
choose the $u_g$. In group $g$ stack its rows, and let $B_g$ denote
the map from $u_g$ to these rows. For a realization its available
space is
\[
           \im B_g+\bigoplus_{i\in g}W_i(x_i).
\]
Intersect these spaces over the parameters of the group before
testing $b_g-A_g y$ for membership. When the sum of parameter
dimensions within each group is bounded, the product-domain
construction and Corollary~\ref{cor:recover} do this over any
field. For a large group over a fixed finite field one may use
Theorem~\ref{th:message} for its fixed-target queries if the
corresponding cut bounds hold for $B_g$.

For this last assertion it suffices to recover a bad realized
group span by the same filtering argument. When testing whether
some failure also avoids the region of one index, constrain the
local parameter at its leaf to avoid that region. Such exclusions
can be accumulated without introducing open-set filling problems.
In the leaf separator test add the \emph{leaf test target}
$(0,1)$ as an extra available column on each excluded region.
Failure is then impossible there and unchanged elsewhere. The
join logic is unaffected. In particular a filter at one site
does not change the matrices $B_g$ or the spaces $D(S)$. After
all the exclusion decisions the local active sets of a remaining
global failure are fixed. The stacked columns including $B_g$
give the required original group span. This proves the recovery
claim without explicitly building the product nerve.

\subsection{Errors and erasures in the observation model}

In the sensor model let $\mathcal B\subseteq V$ be a target
subspace. At a point $x$ we wish to recover every value
$\mu(b)$, $b\in\mathcal B$, from readings at active sensors.
Allow $a$ known erasures and $e$ arbitrary wrong readings among
the others. Sensor positions are distinct even for repeated labels,
and the active set and erased positions are known. The decoder may
be nonlinear.

\begin{proposition}
Recovery for every parameter and every allowed corruption is
equivalent to
\[
 \mathcal B\subseteq
 \bigcap_{\substack{J\subseteq S\\ |J|\le a+2e}} U_{S\setminus J}.
\]
For fixed $a+2e$ and parameter dimension this gives polynomially
many tests over the original field. A basis of the entire recoverable
subspace follows by intersection.
\end{proposition}

\begin{proof}
If the inclusions hold, two messages consistent with a received
word agree at every active position except possibly the erased
ones and the union of their error sets. They agree on every target
by the corresponding span inclusion. Choosing any consistent
message defines a decoder on the promised inputs.

Conversely, a failed inclusion gives a target $b$ and a functional
taking value one on it and zero on the surviving readings at some
point. Compare that message with zero. Their active readings differ
in at most $a+2e$ positions. Erase at most $a$ of them and split
the remaining differences into two groups of size at most $e$ each.
Use the first message's reading on one group and the second's on
the other. Both messages now explain the same received word yet
give different answers. This proves necessity.
\end{proof}

This proof treats erasure and error budgets as cardinality constraints.
For a general collection of allowed erasure and error patterns the
same argument uses the union of one allowed erased set and two
allowed error sets, with each error set interpreted outside the
erased positions. If error sets are upper bounds, every subset of an
allowed error set is permitted. This last convention is required
for the splitting step.

\subsection{From fixed responses to uncertain path sums}

The next three sections address a different source of columns.
Each parameter specifies a finite combinatorial problem. An
algebraic formula for its weighted answer may use subtraction, so
the support of that formula must be justified before its nonzero
test can be used. In Section~\ref{sec:planar} we alter local counts
while preserving attainable costs. In Section~\ref{sec:signs} the
counts themselves are needed and we undo known signs. Finally
Section~\ref{sec:matching} converts the resulting formulas to
systems of the form required by Theorem~\ref{th:main}.

\section{Exact support and four-terminal substitutions}\label{sec:planar}
Two operations on finite sets of nonnegative integers matter here.
Alternative choices take unions. Independent choices add their costs
by Minkowski sum, with $A+B=\{a+b:a\in A,\ b\in B\}$. The support of a
polynomial with nonnegative coefficients respects both operations,
turning polynomial addition into union and multiplication into Minkowski
sum. This permits changing local multiplicities before using a global
determinant.

\subsection{The replacement rule}

A cell has finitely many ports, each carrying a symbol from a finite
alphabet. For each joint setting $s$ it offers a finite set $S(s)$ of
attainable costs. Join ports by requiring equality of their symbols.
Additional constraints can themselves be cells, offering cost zero on
allowed settings and the empty set elsewhere. A global solution chooses
consistent settings and one realization per cell. Costs add.

\textbf{Replacement theorem.} For each cell $v$ choose any nonnegative
polynomials $Q_{v,s}$ with supports $S_v(s)$. Then the full attainable
set is the support of

\[
 Z(z)=\sum_{\text{consistent settings }s}
                  \prod_v Q_{v,s|_v}(z).
\]

Indeed, each product gives the sum of the corresponding local sets and
there is no cancellation between products. The same proof with any ports
left open establishes substitution inside every larger network.

A witness requires no faith in the multiplicities. If the method for
taking the sum permits restricting a joined symbol to one value, fix
one symbol at a time while preserving the target coefficient. This costs
at most the sum of the alphabet sizes over the joins in additional
tests. Once the settings are fixed, prefix sums of local cost sets
split a target $k$ among $p$ cells in $O(p(k+1)^2)$ Boolean operations
using direct convolution and predecessors. It remains to realize the
local choices. A supplied realization or a local witness procedure
suffices.

\subsection{Four ports and a planar exterior}

Consider a bipartite matching problem. A balanced cell has four
distinct terminal vertices labelled $1,2,3,4$ in that cyclic order
on an abstract disc, alternating between the two sides. Its internal
graph need not have a disc embedding. A setting $S$ is the set of
terminals used by exterior edges. Its cost set is the set of red counts
of matchings covering the remaining cell vertices exactly. Only

\[
 \varnothing,\quad 12,\quad 23,\quad 34,\quad 14,\quad 1234
\]

can have nonempty sets, by balance. Write $*$ for $1234$. Suppose the
exterior edges and ordinary vertices admit a supplied plane drawing
outside the mutually disjoint discs, respecting the labelled ports.
Several exterior edges may meet the same port.

\textbf{Planar substitution theorem.} Suppose the six cost sets in every
cell admit nonnegative integer polynomial representatives with
$Q_*\ne0$ and

\[
 Q_\varnothing Q_* = Q_{12}Q_{34}+Q_{14}Q_{23}.                 \tag{P1}
\]

All attainable red counts are then determined by $N+1$ evaluations of
a plane bipartite matching determinant, where $N$ is the original side
size. This assumes the representatives are available. We give a direct
sufficient test and a class requiring no local matching oracle below.

Identity (P1) is the four-vertex relation of
graphical condensation \cite{Kuo}.
Here it is imposed on representatives of the \textbf{sets}. To prove the
claim, replace each cell by the boundary four-cycle. Give its edge
$ij$ weight $Q_{\{1,2,3,4\}\setminus\{i,j\}}/Q_*$ and apply a common
factor $Q_*$ once for that cell. When all terminals are used externally
the internal matching is empty. When exactly two are used, the
remaining edge gives the required weight, or there is no matching.
When none is used the two opposite-edge products sum to
$Q_\varnothing$ after the common factor, by (P1). Exterior red edges
have weight $z$ and blue edges weight one. The replacement rule proves
the assertion once the plane sum is evaluated.

We give the planar sign argument in the bipartite setting of
Kasteleyn's method \cite{Kast}. Take each connected component
separately, returning
zero for unequal sides. In a connected plane bipartite graph assign
signs to edges so that the product around a bounded face of boundary
length $2l$ is $(-1)^{l-1}$, counting boundary occurrences. Choose
a spanning tree in the dual rooted at the outside face. Fix all
non-tree signs arbitrarily and solve for each parent sign from the
leaves up. A bridge occurs twice on its face and does not affect the
constraint.

The product around a simple cycle of length $2h$ with $I$ strictly
interior vertices is $(-1)^{h-1+I}$. Indeed, multiply the bounded face
equations inside it. Each interior edge occurs twice, and Euler's
formula for the closed disc gives the exponent modulo two. On an
alternating cycle of two perfect matchings, $I$ is even because the
interior vertices are matched among themselves. The sign product
therefore cancels the permutation sign change $(-1)^{h-1}$. Decomposing
the difference of two matchings into such cycles proves that the
absolute determinant of the signed row-column matrix gives the desired
sum at every positive evaluation point. Parallel choices, if present,
add in the corresponding entry.

Take $z=1,\ldots,N+1$, where the denominators are positive. Multiply
by the common cell factors before interpolation. The polynomial has
degree at most $N$ by the original cost sets. If the reduced graph
has side size $n$ and $e$ exterior edges, the arithmetic cost with
expanded representatives is

\[
 O\big((N+1)(n^3+e+N)+(N+1)^2\big).
\]

Indeed the total lengths of the six coefficient lists per cell sum
to $O(N)$ over all cells. Interpolation at consecutive points uses
successive differences and basis conversion in quadratic time.
Polynomial coefficient bit lengths suffice for polynomial bit cost.
At each evaluation one can clear denominators by the product of all
$Q_*$ values. Its bit length is bounded by the sum of their bit
lengths. The expansion of any minor into at most $n!$ products bounds
the bit lengths for exact elimination using ratios of minors.
Successive differences grow by at most a factor two per order, and
the binomial basis has denominators dividing $N!$.

For witness recovery try deleting each exterior edge and keep the
deletion whenever feasibility survives. This preserves the drawing and
every local representative. The surviving edges occur in every
remaining solution. They fix all terminal settings, so the replacement
rule finishes recovery with at most $e$ additional determinant tests
for the deletion stage, each using the same interpolation bound.

\subsubsection{Recognizing usable cost sets}

Suppose each of the six sets has the form

\[
 S_j=a_j+\{0,d,2d,\ldots,b_j d\}
\]

with a common positive step within the cell. If the three sums of
opposite sets in (P1) are identical, the offsets and the sums of the
$b_j$ agree across the three pairs. Take

\[
 Q_j=2^{[j=\varnothing]} z^{a_j}(1+z^d)^{b_j}.
\]

These representatives satisfy (P1) coefficient by coefficient. More
generally use any fixed list of primitive finite sets and express each
$S_j$ as a sum of copies of them. If the vector of combined
multiplicities is the same for the three pairs, take products of the
corresponding support polynomials, again doubling the empty setting.
This criterion allows sets with gaps.

For an explicit family put a complete $h$ by $h$ bipartite graph in
each disc. Choose $u$ nonterminal rows and $v$ nonterminal columns
with $u+v\le h-2$. Color their rectangle red. Independently color
all edges in any designated terminal rows red. All other edges are
blue. An allowed terminal deletion leaves side size $h'\ge h-2$.
The chosen $u$ rows can hit precisely $j$ of the chosen columns for
every $0\le j\le\min(u,v)$, since $h'-v\ge u$. Choose those images
first and complete by an arbitrary bijection. The surviving designated
terminal rows contribute a fixed offset. Thus every setting gives the
same interval shifted by this offset, and opposite offsets add to the
number of designated rows. The test applies and also gives local
witnesses directly.

For $h>2$ the true counting polynomials of these cells fail (P1)
already at $z=1$, since $h!(h-2)!\ne2((h-1)!)^2$. The support change
is essential to this particular substitution. Both the number of
discs and the sizes of their complete bipartite interiors are
unrestricted. The exterior can itself have arbitrarily large grids.

\section{Quadratic signs and low-dimensional cuts}\label{sec:signs}
Suppose one reduction gives a signed determinant, another gives a
weight enumerator, and the choices they encode must agree on several
parities. There are two costs to control. How many twists of each
local formula are needed? How much information must pass between
parts of the construction? We give exact answers in a model allowing
arbitrary local weights. They can differ exponentially.

The construction uses finite abelian groups. It handles signs on an
affine set, including phases defined \textbf{only on that set}. This last
feature allows us to sum out shared variables before estimating either
cost. The examples concern Pfaffians, flows and a family of permutations
with unbounded rank under chord endpoint switches.

\subsection{The input to the transfer}

Let $G=\prod_{i\in I}G_i$ be a product of finite abelian groups in
additive notation. Write $G_S$ for the product on $S\subseteq I$,
embedded by zeros, and $\pi_S$ for projection. A character is a
homomorphism into the complex unit circle. Each local formula supplies
the numbers

\[
F_i(\chi)=\sum_{g\in G_i} f_i(g)\chi(g)
\qquad (\chi\in\widehat G_i)
\]

on request. For example, a choice can contribute a monomial with a
permutation sign to $f_i(g)$, and the character can be implemented
by multiplying edge weights. The functions themselves may be given
implicitly.

The desired contraction is

\[
Z=\sum_{x\in L}\theta(x)\prod_{i\in I} f_i(a_i+x_i),
\qquad L\le G,\quad a\in G .
\]

The phase $\theta$ on $L$ has $\theta(0)=1$ and

\[
B(x,y)=\frac{\theta(x+y)}{\theta(x)\theta(y)}
\]

is a bicharacter, multiplicative in each argument. It is symmetric.
The kernel on the full product is zero outside $a+L$ and equals
$\theta(x)$ at $a+x$. In particular, the kernel can remove erroneous
local signs and impose a simultaneous system of linear conditions.
An overall scalar can be carried separately.

We count exact arithmetic operations and character requests. For
constructive bounds assume a fixed common multiple $M$ of the group
exponents and phase orders. Products of cyclic groups, generators of
subgroups, phase values on generators and the table of their pairings
are sufficient data. These have size polynomial in the number of
generators for fixed $M$. We use the cyclotomic field generated by
the $M$th roots of unity, or polynomial coefficients over it. For bit
bounds one must also charge for the sizes of the local answers and
any polynomial arithmetic.

\subsection{Two exact costs}

Translate the local functions by $a_i$, paying the known factor
$\chi(-a_i)$ on a request. We may now use $a=0$. For $T=I\setminus S$
put

\[
P_S=\pi_S L,\qquad K_S=L\cap G_S,\qquad
R_S=\{u\in K_S:B(u,K_T)=1\}.
\]

Here $B(u,A)=1$ means that every pairing with an element of $A$ is one.
Define

\[
N=\{u\in L:B(u,L)=1\},\qquad T_i=N\cap G_i.
\]

\textbf{Transfer theorem.} For any supplied rooted binary tree with leaves
$I$, use the following sizes at nodes identified with their leaf sets.

\[
\begin{aligned}
\text{States across } S,T\colon\quad D_S&=[P_S:R_S],\\
\text{Products at } S=C\sqcup E\colon\quad J_S&=[P_S:R_C+R_E],\\
\text{Requests at leaf } i\colon\quad Q_i&=[G_i:T_i].
\end{aligned}
\]

The root has one state. We have $J_S\le D_C D_E$ and
$D_{\{i\}}\le Q_i$. In addition to the requests, the arithmetic cost
is

\[
O_M\left(\sum_i Q_i\log(2Q_i)+\sum_{S\ {\rm internal}}J_S\right)
\]

with polynomial overhead in the description length per term for
group operations, indexing and phase evaluation. The cut size $D_S$
is the exact complex matrix rank of the kernel across that cut.
Consequently no linear factorization of the kernel through a smaller
space on that edge works for all inputs. The total $\sum_i Q_i$ is
also necessary in the worst case for deterministic exact algorithms
having only individual character requests for arbitrary local
functions. We make no minimality assertion about the number of
arithmetic products or the choice of tree.

\subsubsection{Why the two sides can forget information}

Omit zero rows of the kernel flattened with rows indexed by $G_S$ and
columns by $G_T$. The remaining row indices are $P_S$. Rows $u,v$
have the same support exactly when $u-v\in K_S$, and otherwise have
disjoint support. A nonempty support is a coset of $K_T$. On this
coset the ratio between the two rows with common support changes
under translation by $y\in K_T$ by the character $B(u-v,y)$.
They are proportional precisely for $u-v\in R_S$. In every other
case with common support their inner product vanishes, since a
nontrivial character sums to zero. This proves the rank formula.
Equivalently,

\[
D_S=\frac{|L|}{|K_S|\,|K_T|}\,
     \big|\operatorname{im}(K_S\longrightarrow\widehat K_T)\big|,
\qquad u\longmapsto B(u,\cdot).
\]

The first factor counts compatible cosets. The second measures
interaction on variations that each side can make \textbf{alone}.
An unrestricted cross matrix can therefore overestimate the cost.

For each class $c\in P_S/R_S$ choose a representative $u_c$ and a
completion $z_c\in G_T$ with $u_c+z_c\in L$. Store

\[
m_S(c)=\sum_{x\in u_c+R_S}
\frac{\theta(x+z_c)}{\theta(u_c+z_c)}
\prod_{i\in S}f_i(x_i).
\]

The ratio is independent of the completion by proportionality. At
the root use representative zero to obtain $Z$.

At a join, $R_C+R_E\subseteq R_S$ because $K_T$ is contained in both
complements' subgroups of independent variations. Enumerate
$P_S/(R_C+R_E)$. Its elements are precisely the pairs of child classes
that admit a common completion. In particular their chosen
representatives $u_b,u_d$ are jointly completable whenever any pair
in those classes is. For their parent class $c$, add

\[
m_C(b)m_E(d)
\frac{\theta(u_b+u_d+z_c)}{\theta(u_c+z_c)}
\]

to $m_S(c)$. Replacing the first child's representative by an actual
choice contributes its stored ratio, and then replacing the second
contributes its own ratio with the new first choice held fixed.
Independence of the completion justifies both replacements. This
proves the join rule and counts each feasible pair once.

\subsubsection{Recovering all leaf entries at once}

The restriction of $\theta$ to $T_i$ is a character. Choose an
extension $\lambda_i$ to $G_i$. A character on a subgroup extends
by adjoining one generator at a time. If $k$ is the order of the
new generator modulo the subgroup, take a $k$th root of the
prescribed value on its $k$-fold multiple. The extension has order
dividing the group exponent.

For $t\in T_i$ and any full feasible $x$,
$\theta(x+t)=\theta(x)\lambda_i(t)$. Invert the character sums
$F_i(\lambda_i\psi)$ for all characters $\psi$ of $G_i/T_i$, lifted
to $G_i$. This gives

\[
g_i(c)=\sum_{y\in c} f_i(y)\lambda_i(y)
\qquad(c\in G_i/T_i).
\]

For a coset contained in $P_{\{i\}}$, take any representative $v$
and let $b$ be its class modulo $R_{\{i\}}$. Add

\[
\frac{\theta(v+z_b)}{\theta(u_b+z_b)}\,\lambda_i(v)^{-1}g_i(c)
\]

to $m_{\{i\}}(b)$. This is well defined since $T_i\subseteq R_{\{i\}}$.
The inverse transform on a product of cyclic groups of order dividing
$M$ takes $O_M(Q_i\log(2Q_i))$ operations by performing one cyclic
transform along each coordinate.

\subsubsection{Why all these requests may be necessary}

For fixed outside coordinate $z$ giving a nonempty column at leaf
$i$, its entries are supported on $v+K_{\{i\}}$. In the expansion
against $F_i(\chi)$, the coefficient function of the outside variables
is proportional to

\[
\sum_{y+z\in L} \theta(y+z)\overline{\chi(y)} .
\]

The following argument identifies exactly when this function is
identically zero. Take the Fourier transform in \textbf{all} coordinates.
At a full character $\rho$ the squared modulus of the unnormalized
transform of the kernel is

\[
\begin{aligned}
\left|\sum_{x\in L}\theta(x)\overline{\rho(x)}\right|^2
&=\sum_{u\in L}\theta(u)\overline{\rho(u)}\sum_{x\in L}B(u,x)\\
&=|L|\,|N|\,[\,\rho|_N=\theta|_N\,].
\end{aligned}
\]

Its support projects at leaf $i$ to exactly the extensions of
$\theta|_{T_i}$. Indeed a proposed $\chi$ agrees with $\theta|_N$ on
the intersection $T_i$ precisely when they define one character on
$G_i+N$, which then extends to $G$. Fourier inversion in the outside
coordinates proves the assertion about the coefficient function.

Thus every requested coordinate has a nonzero coefficient polynomial
in the other leaves' character values. These values are independent
coordinates for arbitrary local functions. Over an infinite field a
finite product of nonzero polynomials is nonzero somewhere. Choose an
input where all these coefficients are nonzero simultaneously. On
that input, changing any unqueried active coordinate alone leaves
the deterministic transcript unchanged and changes the answer.
This proves the bound even for adaptive requests. A particular
combinatorial source can have extra relations among its answers, so
this lower bound is specific to the stated access model.

\subsubsection{Restricting the local domains first}

Suppose a source guarantees that $f_i$ is supported on $c_i+V_i$
with $V_i\le G_i$. Intersect the kernel support with the product of
these cosets and translate to a new origin there, returning zero for
an empty intersection. Use the groups $V_i$ and restrict the phase,
retaining its translation factor. A character on $V_i$ can be read
by one request on $G_i$ using any extension and the known translation
factor. No cut rank can increase since the new flattening is a
submatrix up to nonzero scalar. No leaf request bound can increase
either. The new radical contains $N\cap\prod_i V_i$, so the request
count at $i$ is bounded by $[V_i:V_i\cap T_i]\le Q_i$.

This step also explains how to use identities that hold only for
legal choices. Any replacement phase agreeing on the support of the
product inside the affine constraints gives the same answer. For
binary choices one may, for instance, add to a sign exponent any
quadratic polynomial formed by multiplying valid affine equations
by affine forms and summing. One can also add a product $x_e x_f$
whenever the source forbids simultaneous use of $e$ and $f$. The
cost formulas apply to the new kernel. The optimality assertion
concerns each fixed kernel with unrestricted source functions.

\subsection{Eliminating shared variables before choosing a tree}

\textbf{Closure theorem.} Multiply any number of affine quadratic kernels,
allowing their arguments to be affine homomorphisms of shared
variables. Sum out any subset of the variables. The result is either
zero or an explicit scalar times a single affine quadratic kernel.
For fixed $M$ the reduction of the description and the scalar
evaluation take polynomial time, even if the number of terms being
summed is exponential. This operation applies to the kernels. An
arbitrary local weight depending on a hidden variable must first be
accounted for separately.

For multiplication intersect the affine support constraints and
choose an origin there, rejecting an empty intersection. Translating
a phase by a fixed displacement multiplies it by a constant and a
character. Pullbacks and products of the resulting bicharacters are
again bicharacters. This proves the multiplication rule.

For summation write $G=X\times Y$ with $Y$ hidden and put

\[
A=L\cap Y,\qquad R=\{r\in A:B(r,A)=1\}.
\]

At a visible position with lift $a+w$, $w\in L$, summing over the
hidden coordinates gives

\[
\theta(w)\sum_{h\in A}\theta(h) B(w,h).
\]

It vanishes unless $\theta(r) B(w,r)=1$ for every $r\in R$, by
translation. These are linear character equations in $w$ since
$\theta|_R$ is a character. If there is no solution the whole kernel
vanishes. Choose one solution $w_*$ and set

\[
W=\{d\in L:B(d,A)=1\}.
\]

Every surviving visible point has a lift $a+w_*+d$ with $d\in W$.
Indeed, the difference $u$ from $w_*$ of any lift satisfying the
equations pairs trivially with $R$. Its character on $A$ descends to
$A/R$. On that quotient the pairing is nondegenerate, so every
character there is given by pairing with an element of $A/R$.
Subtract a representative of that element from $u$ to obtain $d$.

The reduced support and normalized phase are therefore

\[
\pi_X(a+w_*)+\pi_X W,\qquad
\theta'(\pi_X d)=\theta(d)B(w_*,d)\quad(d\in W).
\]

Two possible $d$ differ by an element of $W\cap Y=R$. The equations
for $w_*$ make the phase independent of that choice. Its polar form
is the pairing induced from $B|_{W\times W}$. The remaining scalar is

\[
\kappa=\theta(w_*)\sum_{h\in A}\theta(h)B(w_*,h),
\qquad |\kappa|^2=|A|\,|R|.
\]

The squared modulus follows by the same orthogonality calculation as
before. In particular every point of the stated support survives.

\textbf{Exact scalar evaluation.} The summand descends to $A/R$ and the
sum picks up a factor $|R|$. Split the nondegenerate quotient into
its primary components, mutually orthogonal by coprime orders. In a
nontrivial $p$-component of exponent $n=p^e$, take an element $u$ of
order $n$. Its pairing character has order $n$, so some $v$ pairs
with $u$ to a primitive $n$th root. If either self-pairing is
primitive, split off the cyclic group it generates. Otherwise the
two-by-two pairing matrix in exponents of a primitive $n$th root has
diagonal divisible by $p$ and off-diagonal a unit. Its determinant is
a unit. Pairing a proposed relation with $u,v$ proves their span is
$(\mathbb Z/n)^2$ and nondegenerate. In either case subtracting the
unique representative of the pairing character on the chosen block
splits off its orthogonal complement. Repeat. The phase factors on
orthogonal summands and each block sum has at most $M^2$ terms.

All group manipulations above reduce to linear congruences. For
example embed cyclic coordinates of order $p^k$ as multiples of
$p^{e-k}$ modulo $p^e$ for the largest relevant exponent. To reduce
a system over $\mathbb Z/p^e$, move a nonzero entry of least
$p$-adic valuation to the pivot, normalize its unit part and clear
its row and column by multiples. Every remaining entry was divisible
by the pivot before clearing. Recursion gives diagonal congruences,
solution generators and quotient presentations. Relations among a
list of generators are obtained as the kernel of the map listing
them as columns. Phase values on arbitrary combinations follow by
the defining identity for $B$. Thus subgroup sizes, representatives,
character extensions and the stated nondegenerate blocks can all
be found from the compact data.

\textbf{Changing representation.} A Fourier change at a variable is the
operation of introducing its dual variable, multiplying by the
evaluation pairing and summing out the original variable. The
evaluation pairing as a function of both variables is a quadratic
phase. Consequently the closure theorem covers any sequence of
partial Fourier transforms and affine identifications. Arbitrary
local functions stay outside the elimination and transform by the
inverse transpose change of basis in the contraction. Invertible
changes confined to individual leaves preserve every cut rank.
The number of character requests can change because the allowed
local observations depend on the representation.

\subsection{A cut invariant that can be read before contraction}

The function $S\mapsto\log D_S$ is symmetric and submodular. This
permits joint estimates on overlapping proposed cuts. For a direct
proof introduce the subgroup

\[
\Lambda=\{(x,\rho)\in L\times\widehat G:
                  \rho|_L=B(x,\cdot)\}.
\]

Let $\Lambda[S]$ require both $x$ and $\rho$ to be supported in $S$,
with the latter trivial on $G_T$. The possible $x$ are exactly
$R_S$. Indeed the character on $L$ must descend to $P_S$, which is
equivalent to being trivial on $K_T$, and that character can then
be extended to $G_S$. There are $|G_S|/|P_S|$ extensions for each
such $x$. Hence

\[
D_S=|G_S|/|\Lambda[S]|.
\]

The intersection of $\Lambda[S]$ and $\Lambda[U]$ is
$\Lambda[S\cap U]$ and their sum lies in $\Lambda[S\cup U]$.
Taking sizes and cancelling the factors $|G_S|$ gives
$D_S D_U\ge D_{S\cap U}D_{S\cup U}$. Symmetry follows from matrix
transposition. No search for an optimal tree is needed to verify
the cost of a supplied decomposition.

\subsection{Application to perfect matchings with parity constraints}

Partition the vertices of a loopless graph into ordered pieces. A
local choice covers each vertex exactly once, by an internal matching
edge or by marking one incident external edge. For each external
edge the two marks at its ends must agree. We may impose arbitrary
additional affine binary tests on the selected edges. Give each
internal edge its weight, and assign the weight of an external edge
to just one of its two marks, with unit weight at the other end.
After agreement each perfect matching has one encoding of exactly
its original weight.

Let $G_i$ have one binary coordinate for each internal edge and each
possible mark in piece $i$. Write all global tests, including mark
agreement, as $\sum_i H_i x_i=b$. Use $H_S$ for the map on the
coordinates of $S$. Let $A_i$ have a one between interleaving
internal edges in the local order and zero elsewhere, including all
mark rows and columns. Choose any binary diagonal $\Delta_i$, and
put $r_i=\operatorname{rank}_{\mathbb F_2}(A_i+\Delta_i)$.

\textbf{Matching consequence.} All weighted perfect matchings passing the
tests can be summed with at most
$2^{r_i+\operatorname{rank} H_i}$ Pfaffian requests per piece, with
cut sizes exactly

\[
D_S=|\operatorname{im}H_S\cap\operatorname{im}H_T|
\]

for this encoding. These bounds apply to the whole red-count
polynomial by assigning weight $t$ to red edges. Given the orders,
tree and diagonals, logarithmic bounds on the local exponents and
on the dimensions of the intersections suffice for deterministic
polynomial time.

\subsubsection{One Pfaffian for all possible exposed sets}

We use Lieb's sub-Pfaffian summation identity \cite{Lieb}, in the weighted form
of Giuliani, Jauslin and Lieb, Theorem 2.7 \cite{GJL}.
We give a direct proof with the signs placed on the internal edges.

Use positions $1,\ldots,n$ in one piece, appending a dummy last
position if $n$ is odd. Let $m_u$ be the sum of the weights of all
marks available at $u$, with dummy value one. For $u<v$ put

\[
C_{uv}=(-1)^{v-u-1}\sum_{e=uv\ {\rm internal}} w_e + m_um_v
\]

and extend skew-symmetrically, with zero diagonal. The Pfaffian of
$C$ sums exactly the local choices with the additional sign
$(-1)^{\operatorname{cr}(M)}$, where $M$ is the internal matching
and $\operatorname{cr}$ counts interleavings.

Indeed in the Pfaffian expansion reorder each pair internally into
increasing order. Two such pairs contribute odd inversion parity
precisely when their endpoints interleave. Fix $M$ and the marks,
including the dummy if present. The unused positions form an even
set paired by the $m_um_v$ terms. For an internal pair $u<v$ the
parity of the number of auxiliary pairs crossing it is the parity of
the number of unused positions strictly between $u$ and $v$. This is
$v-u-1$ plus the number of other internal edges crossing $uv$,
modulo two. Summing over $M$ counts internal crossings twice, so the
explicit entry signs cancel the crossings between auxiliary and
internal pairs.
The remaining signed sum over auxiliary pairings is one. Pair the
first unused position with each possible partner in order and apply
induction, obtaining an alternating sum of an odd number of ones.
This proves the formula even when no marks are possible at some
vertices.

Every character twist is just a sign on each marked or internal
weight. Also multiply each such weight by $\mathrm i$ when its
diagonal bit is one. To undo the resulting local phase use

\[
\theta_i(x)=
(-1)^{\sum_{e<f}(A_i)_{ef}x_ex_f}
\mathrm i^{-\sum_e(\Delta_i)_{ee}x_e}.
\]

Its polar form is $(-1)^{x^T(A_i+\Delta_i)y}$ since addition of
bits is modulo two. Use the product of these phases on the solution
coset of the global tests, translating to its origin and retaining
the constant. An inconsistent system gives zero immediately.
The pairing between disjoint pieces is trivial. Hence $R_S=K_S$,
and the map $x_S\mapsto H_Sx_S$ identifies $P_S/K_S$ with the stated
intersection. Moreover $T_i$ contains
$\ker H_i\cap\ker(A_i+\Delta_i)$, proving the request bound.

Here the domain restriction above has an immediate use. Each local
vertex has odd incidence among its internal edges and possible
marks. Eliminate these parity equations inside each piece before
estimating the ranks. If the columns of $V_i$ now denote a basis
matrix for the homogeneous local equations, one can use
$V_i^T(A_i+\Delta_i)V_i$ and $H_iV_i$ in the two local rank bounds.
The new global right hand side must include the chosen local origins.
Products of incident choices at the same vertex are also available
as vanishing quadratic terms because legal local incidence is
exactly one.

For completeness, a Pfaffian over a field takes polynomial time by
isolating any nonzero entry as the first skew pair, then adding
multiples of its two rows and corresponding columns to clear their
other entries. Simultaneous additions preserve the Pfaffian by
alternating multilinearity, a simultaneous transposition reverses
its sign, and the isolated pair gives a scalar factor. A nonempty
zero matrix gives zero. For red counts, evaluate at integers from
zero through the maximum possible degree and interpolate. At these
points the entries have polynomial bit size, and elimination entries
are ratios of minors of the original matrix by the Schur complement
formula. Pfaffians and intermediate weighted counts also have
polynomial bit size by expansion into choices of at most polynomially
many edges. In the tree each inverse transform divides only by its
local group size and each leaf occurs once in a product. With
nonnegative unit counting weights, an edge deletion preserving a
positive requested coefficient allows the usual successive recovery
of a matching. Deleted weights can be set to zero throughout.

\subsubsection{A family escaping the global rank bound}

Take odd $m\ge3$ and private strings $T_1,\ldots,T_m$ of arbitrary
odd lengths at least three. Their letters are all distinct, and
$U,V$ are two further letters. Place the word

\[
U\,V\,T_1\cdots T_m\,U\,V\,T_m\cdots T_1
\]

around a blue cycle, keeping the order \textbf{within} each string on
both appearances. Equal letters give red chords. Each private letter
crosses the other letters in its string and the two special letters.
Each special letter crosses all others. These counts are even, so
each chord has an even number of intervening positions and joins
opposite bipartition classes. No chord joins neighbors. This gives a
single permutation on $n=2+\sum_j |T_j|$ rows and as many columns.

These graphs satisfy the strict Hall bound of two extra neighbors
for nonempty sets of at most $n-2$ rows. Two or more runs already
have that many blue neighbors. For a single run of $r$ rows, if all
its red neighbors were among its $r+1$ blue neighbors, the interval
of those rows and columns would have exactly one outgoing chord.
The shorter of this interval and its complement has length between
three and $n$. A whole $UV$ inside forces two outgoing chords since
equal special letters are $n$ positions apart. Without a whole
$UV$, the interval meets at most one run of private positions and
all its letters are distinct, also impossible.

Use one piece for the four special positions and one per doubled
private string. In inherited linear order each piece has two runs.
The red chords in it pairwise interleave and its internal blue edges
join consecutive positions. Set diagonal bits to one just on red
edges to get $r_i=1$. There are four external blue incidences per
piece. With only mark agreement, a cut has one intersection bit per
external edge crossing the cut, by independence of the equality
rows. Join the special piece successively to the private pieces in
increasing order. Every prefix and every single piece has at most
four crossing blue edges. Thus

\[
Q_i\le32,\qquad D_S\le16,\qquad J_S\le256 .
\]

The local orders may be arbitrarily large. All red-count coefficients
are recovered with these bounds, charging for polynomial arithmetic.

For comparison consider the single global chord formula. For a chord
$i$ let $f_i<l_i$ be its positions in the displayed word and put
$L_j(e)=[f_j<e<l_j]$. Endpoint switching permits arbitrary binary
$s_i,b_i$, with off-diagonal entries

\[
M_{ij}=[i,j\text{ interleave}]
+s_i L_j(f_i)+b_i L_j(l_i)+s_j L_i(f_j)+b_j L_i(l_j).
\]

Even with free diagonal its rank is at least $m-1$. Restrict to the
first three private letters of each string. In a block strictly above
the block diagonal, nesting makes all rows identical, equal in
column $k$ to $s_k+b_k$. In block $j$ for $2\le j\le m$ take a
difference of two of its rows that differ on that block if possible.
It vanishes on all later blocks. Otherwise its symmetric diagonal
block is constant, say $\delta$. Writing the three local indices
as $1,2,3$, the off-diagonals
$1+b_1+s_2,1+b_1+s_3,1+b_2+s_3$ force
$s_2+b_2=1+\delta$. Subtract a row of block $j-1$ from a row of
block $j$. Again later blocks vanish and the middle column of block
$j$ gives one. The $m-1$ resulting rows are independent by their
last nonzero blocks. This separates the two cost measures on the
same ordered instances. It gives no lower bound for unrestricted
matching algorithms.

\subsection{Application to flows and quadratic spin interactions}

Over a fixed prime field $\mathbb F_p$, take one variable $x_e$ per
directed edge, an incidence matrix $H$, and vertex demands $b$.
Let $\omega$ be a primitive $p$th root of unity. Consider

\[
\sum_{Hx=b}\omega^{q(x)}\prod_e f_e(x_e)
\]

where $q$ is any quadratic polynomial over the field. Weights may
record the number of nonzero edges or exclude zero entirely. Write
$A_{S,T}$ for the cross matrix of the polar form of $q$ across an
edge partition, and let $U_S,U_T$ have columns forming bases of
$\ker H_S,\ker H_T$. If the demands are feasible, the exact cut
exponent for this representation is

\[
\log_p D_S=
\dim(\operatorname{im} H_S\cap\operatorname{im} H_T)
+\operatorname{rank}(U_S^T A_{S,T}U_T).
\]

Indeed the independent variations are precisely the two spaces of
circulations. With at most $b_0$ vertices incident to both sides of
each tree cut, the first summand is at most $b_0$, since a shared
divergence must vanish everywhere else. If the second summand is at
most $c$, the joins use at most $p^{2(b_0+c)}$ products each and
each leaf uses at most $p$ requests. Dense interactions may disappear
from this bound. For example adding
$(Hx)^T D x$ with an arbitrary compatible matrix $D$ leaves the
second term unchanged, as it restricts to the linear weight
$b^TDx$ on the feasible set.

There is an exponential separation even without constraints. On
$2h$ binary spins take
$\theta(x)=(-1)^{\sum_{j=1}^{2h-1}x_jx_{j+1}}$. The polar form has
trivial radical. Its null equations force all even coordinates to
zero from the left endpoint and all odd coordinates to zero from the
right. Treating the product of weights as one arbitrary function
would therefore need $2^{2h}$ character requests in the one-leaf
model. When the individual factors are available, join the spins
in order. Each proper prefix has cross rank one, each leaf has two
requests and each join takes at most four products. This illustrates
why factor access is an explicit hypothesis of the transfer.

\subsection{Context}

The roles of linear constraints and cut ranks have precedents in
Navin Kashyap's work on tree realizations of linear codes \cite{Kashyap}
and in the tree tensor network analysis of Van den Nest, Dür, Vidal and Briegel \cite{VdN}.
The formulas here are derived directly to specify the character
access required of a reduction, its cost after eliminating hidden
variables and the effect of restricting both sides of a cut to
feasible variations.

\clearpage
\section{Parametric matching and switches in linear systems}\label{sec:matching}
Here is a way to use the other transfers together. A graph can acquire
or lose edges as parameters vary. At each point we want a perfect
matching with a specified number of red edges. Both the selected edges
and the intermediate algebraic witnesses may change with the point.

\textbf{Theorem.} Let the parameter domain be a rational simple polytope
$P$ of fixed dimension. Each edge of a given bipartite graph is present
on a specified closed rational polytope in $P$. There is a polynomial
size reduction of universal exact matching on this family to one span
membership over a rational function field. One can use ordinary
rational linear algebra instead in either of these settings.

\begin{itemize}\item The fixed graph has a supplied edge signing under which all perfect
  matchings contribute with the same determinant sign.
\item The input includes the disc presentation and polynomial size support
  representatives in Section~\ref{sec:planar}. Only exterior edges switch.
  The internal representatives are fixed.
\end{itemize}

Below we also allow combinations of local formulas corrected in Section~\ref{sec:signs}. The rational function field in the general assertion
matters. Testing symbolic rank can itself involve polynomial identity
testing. Already a constant family contains the original exact matching
question.

\subsection{A switch for a linear calculation}

A weighted directed acyclic graph with source $s$ and sink $t$
represents the sum, over paths from $s$ to $t$, of products of arc
weights. Additions and products use parallel and serial composition
with separate copies. A weight can be a field constant or a constant
times an input bit or its complement.

Write $A$ for the weighted adjacency matrix, $B=I-A$. Since $A$ is
nilpotent, the represented scalar is $e_s^T B^{-1} e_t$. It is
nonzero exactly when the equations

\[
 Bu=e_t v,\qquad e_s^T u=1
\]

are consistent in $u,v$. This is span membership with constant target.
For a product of a bit $\delta$ and an unknown $u_j$, use a new
unknown $w$. Introduce a private equation with right side zero, coefficient $-1$ on
$u_j$ and coefficient one on either of two copies of the column for
$w$. The on-copy contributes the desired multiplier at the original
equation, the off-copy contributes zero there. With exactly one
copy available this forces the required contribution. Equivalently
one has the two possible columns of the equation system, selected
by a literal. For a complement exchange the two modes. All other
constant columns are always available.
Apply this construction separately to every occurrence.

For a bit indicating membership in a polytope
$\{x:l_j(x)\ge0\ \forall j\}$, use the polytope itself as the on
region. Give the off column identical copies on the closed halfspaces
$l_j(x)\le0$ intersected with $P$. Delete identically true tests on
the affine hull before doing this. Away from a finite union of proper
hyperplanes exactly one mode is present, possibly with repeated
identical columns. On the hyperplanes both modes can be available.

There is an exact reason to allow the overlap. For a fixed target,
success of the span test is closed because the regions are closed.
So is existence of a matching, by the finite union over matchings
of the intersections of their edge regions. Two closed success loci
agreeing on the dense generic part of $P$ need not be equal, but one
is all of $P$ precisely when the other is. Hence the universal question
is unchanged. At a tie one must recover a matching by using actual
edges, or take a nearby generic chamber with the point in its closure.
Any matching there extends to that point. Individual linear solutions
using both switch modes need not decode at ties.

Now Section~\ref{sec:filling} eliminates the common real parameter from
this system, preserving the field. The columns for all switches use
the \textbf{same} point. No splitting into independent parameter copies is
valid here.

\subsection{Getting the scalar from the graph}

We use the symbolic bipartite matching determinant of Edmonds
\cite{Edm} and mark an additional statistic. For side size $n$, give each edge $e$ a distinct formal variable
$y_e$, a presence bit $\delta_e$ and a color $\rho_e\in\{0,1\}$.
Put $\delta_e y_e z^{\rho_e}$ in its matrix entry, adding contributions
of parallel edges. Work over $\mathbb Q(y_e:e\in E)$. The coefficient
of $z^k$ in the determinant is nonzero exactly when the required
matching exists. Its monomials are distinct even for matchings of
opposite permutation sign.

For background on combinatorial representations of determinants
see \cite{MV}. Here are polynomial size path representations of the steps in this
assertion. Discard impossible $k$ first. Interpolate a determinant
of degree at most $n$ in $z$ from $n+1$ fixed distinct positive integer
values. For each value the matrix $D$ has entries that are sums of
switched constants. To represent $\det D$, let
$d_j=[u^j]\det(I+uD)$. Logarithmic differentiation gives

\[
 d_0=1,\qquad
 d_j=\sum_{i=1}^j
 \frac{(-1)^{i-1}}{j}\operatorname{tr}(D^i)d_{j-i}.
\]

Make vertices $0,\ldots,n$ with one path module from $j-i$ to $j$
for each multiplier in this recurrence. Use $i$ layers of transitions
of $D$, with a separate copy for each starting index and only its own
return admitted, to represent the trace. The total path sum from zero
to $n$ equals $d_n$. The construction shares the previously reached
vertex without expanding all paths to it. It works over characteristic
zero fields with a polynomial number of vertices, arcs and bits in
the rational constants. All formal coefficients in the final linear
test can be given as arithmetic expressions of polynomial size.
The switch equations can use the last unit vector as target, so no
symbolic basis search is needed in Section~\ref{sec:filling}.

For a common-sign signing, replace the formal edge variables by the
signs. Every subgraph inherits that signing. In the disc case, replace
the cells as in Section~\ref{sec:planar}. Sign the \textbf{full} plane graph once, retaining
the signs when exterior edges are disabled. At each interpolation
point include the cell factors. All matchings now have the same
sign over the entire family, so interpolation without taking absolute
values gives the desired polynomial up to one global sign. If the
full graph has no perfect matching its determinant is identically
zero. Parallel alternatives can be represented by parallel paths.
The bit bounds follow from the bounds on representatives and the
determinant construction.

This proves the theorem. Even at one parameter point the two terms
of the all-ones two by two determinant cancel. A symbolic answer
cannot in general be read by setting all its variables to one.

\subsection{Many local sign corrections and parity constraints}

Suppose the full graph has the ordered pieces, bit constraints,
diagonals and binary tree of Section~\ref{sec:signs}. Allow arbitrary edges to switch.
For fixed parameter dimension we obtain a rational linear test of
polynomial size whenever the local character request bounds are
polynomial and the cut state counts are bounded by a constant.
If the joins just accumulate a sequence of single pieces, polynomial
cut state counts suffice as well. This includes the family in Section~\ref{sec:signs}
with unbounded global switched rank, now with changing edge sets.

To see this, first represent a local Pfaffian of even order $2h$ by
paths. Use the block diagonal skew matrix $J$ with $h$ consecutive
standard pairs, upper entry one. For the switched matrix $C$,

\[
 f(u)=\operatorname{Pf}(J+uC),\quad f(0)=1,\quad
 f(u)^2=\det(I+uJ^{-1}C).
\]

The square identity follows by simultaneous row and column elimination
into skew pairs, under which the determinant and the Pfaffian squared
transform alike. The top coefficient is $\operatorname{Pf}(C)$.
The trace recurrence above applies with $D=J^{-1}C$ and an extra
factor $1/2$ in every multiplier, by taking the logarithmic derivative
of the square. Products of mark sums in an entry need only two
successive path modules. All constants here lie in $\mathbb Q(\mathrm i)$.

The character inversion and leaf sums are linear combinations. Each
tree join has a constant tensor of coefficients with three state
indices multiplying two child messages. The root has a singleton
output index. To obtain a polynomial path description even for a
deep tree of bounded states, choose a vertex whose removal leaves
components with at most half the vertices each. Such a vertex exists
by moving into any component larger than half until there is none.
Expand over its at most three incident indices. For each choice,
multiply its entry and the component contractions with those indices
fixed. Repeat inside the components. Each original vertex is copied
at most a constant factor per level at logarithmically many levels.
This yields a polynomial expression of sums and products of path
modules and therefore a polynomial path module. For successive
single-piece joins use a layer per join with transitions indexed by
old and new state, summing over the added piece's state on each
transition. This uses polynomial size even with polynomial layer width.

Use these modules at each interpolation point. The nonzero test is for
the actual coefficient, after correcting all signs and imposing all
parities. Replace every complex rational equation by its two rational
coordinate equations, enabling both real columns of each complex
unknown together. All constants have polynomial bit length under the
bounds in Section~\ref{sec:signs}. Section~\ref{sec:filling} now applies.

\clearpage
\section{Coalitions, integer decomposition and prices}\label{sec:quotas}
Suppose bundles must be prepared before the agents announce their
preferences. Once preferences are known we may permute whole bundles.
When can \textbf{every} preparation respecting the quotas serve every
allowed profile?

The useful change of domain is from simultaneous objections to the
intersection of two convex sets. One records bundles a coalition
rejects. The other records how much of the stock a prescribed number
of bundles can occupy while the remainder is still divisible. A
separating price proves existence. Under a common matrix condition
the converse holds as well, because a fractional intersection produces
an actual partition with a Hall obstruction.

For background on relaxations of envy freeness for indivisible
goods see \cite{Car,PR}. We specify explicitly the convention for
zero values. For nonnegative additive valuations $v_i$, a complete allocation
$(B_i)$ is envy-free up to any good (EFX) if
$v_i(B_i)\ge v_i(B_j\setminus\{g\})$ for every $i,j$ and every
$g\in B_j$, even a good worth zero to $i$.
We obtain a cut criterion for EFX on bipartite multigraphs.
It allows an arbitrary number of
agents, crossing quotas, different rankings, and bonuses of unbounded
size. The criterion becomes necessary as well as sufficient for
robust relabeling under a gap hypothesis. The unrestricted EFX
conjecture remains outside this result.

\subsection{From coalitions to two polytopes}

Let $n\ge1$ be the number of agents and $M$ a finite stock of goods.
Identify a bundle with its incidence vector in $\{0,1\}^M$, and
write $\mathbf1$ for the whole stock. A legal bundle belongs to

\[
P=\{x\in[0,1]^M\mid l\le Ax\le u\}.
\]

The bounds are integral and $A$ is totally unimodular, meaning that
every square subdeterminant is $0,1$ or $-1$. Assume
$\mathbf1/n\in P$. A preparation is a decomposition of $\mathbf1$
into $n$ integral members of $P$.

Each agent $i$ has a set of acceptable legal bundles. These sets can
depend on the profile but must be defined before selecting a
preparation. They can encode sufficient conditions for a more
complicated comparison between bundles.

For each nonempty coalition $S$ put $t=n-|S|+1$. Let $Q_S$ be the
convex hull of the legal bundles rejected by \textbf{every} member of $S$.
Use the empty set if there are none. Define

\[
K_t=tP\cap\bigl(\mathbf1-(n-t)P\bigr),
\qquad 0P=\{0\}.
\]

\textbf{Transfer theorem.} If
\[
                tQ_S\cap K_t=\varnothing
                \qquad\text{for every nonempty }S,
\]
every preparation can be assigned bijectively to the agents using
acceptable bundles only. For a nonempty $Q_S$ the condition is
equivalent to existence of a real price vector $c_S$ with
\[
 t\min_{x\in Q_S} c_S\cdot x
       > \max_{z\in K_t} c_S\cdot z .
\]
If every nonempty $Q_S$ is obtained by tightening integral bounds
on the same rows of $A$ and on individual coordinates, the condition
is also necessary for every preparation to admit such an assignment.

\textbf{Proof.} First, any polytope of the displayed quota form is integral.
Stacking the rows of $A,-A,I,-I$ preserves total unimodularity by
expansion along unit rows and removal of signs. At a vertex an
independent tight subsystem therefore has determinant $\pm1$, giving
integral coordinates. The same argument applies to intersections
of integral dilates, reflections and integral translates of such
systems with common rows.

Second, the integral decomposition property for totally unimodular
systems \cite{Baum} is especially simple here. An integral $z\in kP$ for a positive integer $k$ splits into
$k$ integral members of $P$. For $k>1$ the intersection
$P\cap(z-(k-1)P)$ contains $z/k$ and hence has an integral vertex.
Take it as the first member and continue with the remainder.
This proves existence of a preparation and shows that $K_t$ is
exactly the convex hull of sums of $t$ bundles from preparations.
Indeed its integral vertices split on both sides, with the empty sum
used for a zero remainder.

In a given preparation, Hall's condition \cite{Hall} fails precisely when some
$S$ sees at most $|S|-1$ acceptable bundle positions in total.
Equivalently, $t$ positions are simultaneously rejected by $S$.
Their sum belongs to $tQ_S\cap K_t$, proving sufficiency. Here the
positions are distinct even if two bundles are empty. The price
criterion follows by strict separation of disjoint compact convex
sets. For instance, the vector from a nearest point of $K_t$ to a
nearest point of $tQ_S$ separates them, by minimizing squared
distance along segments in either set.

Under the tightening hypothesis, a nonempty intersection has an
integral vertex $z$. Split $z$ into $t$ integral members of $Q_S$
and $\mathbf1-z$ into $n-t$ integral members of $P$. Each integral
member of $Q_S$ is a rejected bundle, since a zero-one vector is
never a nontrivial convex combination of other zero-one vectors.
This preparation violates Hall's condition, proving necessity. $\square$

One may use an outer bound on $Q_S$ for sufficiency. In particular,
if every rejected bundle costs at least one at nonnegative prices
and the entire stock costs less than $t$, the coalition is settled.
The full criterion keeps the complement constraint and permits signed
prices. It also separates the order of choices. A common $P$ works
for any collection of profiles for which the certificates exist
individually, even when the profiles form an infinite family.

\subsection{When an odd component replaces a price}

The common matrix in the converse matters. Take three agents, six
goods, and only the quota of two goods per bundle. Two agents accept
every pair. The third accepts the pairs that cross a fixed partition
of the goods into two triples. Every preparation has a crossing pair
by parity. Yet for the singleton coalition of this third agent the
six internal pairs have mean $\mathbf1/3$, so $3Q_S$ contains
$\mathbf1\in K_3$. The intersection even has an integral point.
What fails is its decomposition into rejected pairs.

For arbitrary pair preferences this gap can be closed exactly.
With $2n$ goods and the same size quota, form the graph $F_S$ on
goods whose edges are pairs rejected by all members of $S$. Every
preparation can be relabeled acceptably if and only if for every
nonempty $S$ some set $U$ of goods satisfies
\[
      \operatorname{odd}(F_S-U)-|U|\ \ge\ 2|S|,
\]
where $\operatorname{odd}$ counts components of odd order.
Indeed, a matching of size $t$ in $F_S$ extends to a preparation
by pairing remaining goods arbitrarily. This witnesses failure
of Hall's condition, and every failure arises this way. Thus the
maximum matching size must be at most $n-|S|$. The displayed test
follows from the Tutte--Berge formula \cite{Berge}.

For nonnegative additive EFX this is a criterion directly on the
valuation rows. Put $M_i=\max_g v_i(g)$. Use the edge $gh$ in
$F_S$ exactly when
\[
               v_i(g)+v_i(h)<M_i\quad\text{for every }i\in S.
\]
A pair reaching $M_i$ weakly beats every remaining singleton after a
deletion. A pair below $M_i$ leaves a favorite good outside, where
it survives deletion of its partner. No conjecture on the existence
of an EFX preparation enters this equivalence.

For instance, mark in each row all goods worth at least
$M_i-\min_g v_i(g)$. If each nonempty $S$ collectively marks at
least $2|S|-1$ distinct goods, the odd-component test holds.
Those goods are isolated in $F_S$, and the total number of odd
components is even because there are $2n$ vertices.

\subsection{A cut criterion for EFX}

Let the goods be the edges of an $n$-regular bipartite multigraph
$G=(L,R,E)$ with $|L|=|R|=q\ge2$. Parallel edges are distinct goods.
Each bundle must be a perfect matching. Thus every bundle takes one
good from each class on the left and one from each class on the
right. Use the vertex-edge incidence matrix and unit quotas. This
matrix is totally unimodular. Negate the rows on the right, then
expand any square minor along a column with at most one nonzero
entry, or use the zero sum of its rows if all columns have two
nonzero entries.
The uniform point is feasible by regularity.

For each agent $i$ mark a nonempty set $D_i$ of edges incident with
a single vertex of her choice. Different agents can use either side
and can share vertices or marks. Write her nonnegative additive values
in the form
\[
 v_i(e)=a_i(l)+b_i(r)+d_i(e)+h_i(e),
 \qquad e=lr ,
\]
where $h_i$ vanishes off $D_i$ and is nonnegative on $D_i$.
The other summands may have either sign. Write
\[
 \ell_i=\min_{e\in E}v_i(e),\qquad
 W_i=\max_B\sum_{e\in B}d_i(e)-\min_B\sum_{e\in B}d_i(e),
\]
with extrema over perfect matchings. Assume
\[
 W_i+\max_{e\in D_i}h_i(e)-\min_{e\in D_i}h_i(e)\le\ell_i .
 \tag{Q1}
\]
For example, $W_i$ is bounded by the sum over the left vertices of
the ranges of $d_i$ on their incident edges. The functions $a_i,b_i$
and the common level of the bonuses on $D_i$ have no upper bound.

Given $S\ne\varnothing$ let $H_S$ be the graph after removing
$\bigcup_{i\in S}D_i$. For edge counts in this graph write $e_{H_S}$.

\textbf{Cut theorem.} Suppose for each such $S$ there exist $X\subseteq L$
and $Y\subseteq R$ satisfying
\[
 e_{H_S}(X,R\setminus Y)
       < (n-|S|+1)(|X|-|Y|).
 \tag{Q2}
\]
Then every decomposition into perfect matchings admits a relabeling
that gives complete EFX. One relabeling works simultaneously for all
profiles satisfying (Q1) with the same marks. If in addition
\[
 \min_{e\in D_i} h_i(e)
      > W_i+\max_{e\notin D_i}v_i(e)
      \quad\text{for each }i ,
 \tag{Q3}
\]
condition (Q2) is necessary for every decomposition to admit an
EFX relabeling.

\textbf{Proof.} Declare a matching acceptable to $i$ if it meets $D_i$.
A matching contains at most one of her marks. The sum of the vertex
terms is the same in every matching. Consequently if she gets an
acceptable matching, any other matching exceeds her value by at most
the left side of (Q1). Deleting any good reduces that other matching's
value by at least $\ell_i$, including the possible case $\ell_i=0$.
This proves EFX.

Under (Q3), if she misses her marks, some other bundle contains a mark.
It also contains an unmarked edge since $q\ge2$. Even after deleting
that edge the bonus exceeds the possible loss from the residual
terms and the deletion. She violates EFX. Thus acceptability is exact
under (Q3).

For coalition $S$ the rejected hull is the perfect matching polytope
with all removed edges fixed to zero, by integrality. A simultaneous
obstruction in the transfer theorem is equivalent to a spanning
$t$-regular subgraph of $H_S$. Its complement in $G$ is automatically
$(n-t)$-regular. Equivalently send $t$ units into each left vertex,
use the remaining edges with unit capacity from left to right, and
send $t$ units out of each right vertex. For a cut with left and
right source-side vertex sets $X,Y$, the capacity is
\[
 t(q-|X|)+e_{H_S}(X,R\setminus Y)+t|Y|.
\]
By integral max-flow min-cut \cite{FF} the subgraph fails to exist exactly
when some cut has capacity below $tq$, which is (Q2). This proves
both implications. The assignment depends only on the marks and
the preparation. $\square$

The cut also gives the price certificate directly. Put unit price
on the remaining edges from $X$ to $R\setminus Y$ and zero elsewhere.
A rejected matching must pay at least $|X|-|Y|$ since at most
$|Y|$ of the vertices of $X$ can use $Y$. Inequality (Q2) says the
whole stock costs less than $t$ times this minimum charge.

\subsection{An obstruction visible only across several classes}

For every $n\ge3$ take the complete bipartite graph with $n$ vertices
on each side. Number the agents and the vertices on each side from
$1$ to $n$. Agents $1,2$ mark the first $n-1$ edges in their own
rows. Each remaining agent marks only the last edge in her own row.

For any proper coalition containing agent $1$ or $2$, the corresponding
row has residual degree one, strictly below $t$. For a coalition
containing neither, the last column has degree $n-|S|<t$. Either
deficient degree rules out a $t$-regular subgraph.

For the full coalition $t=1$ and every vertex still has positive
degree. Yet the first two rows can only use the last column. Taking
these rows as $X$ and that column as $Y$ proves (Q2). The obstruction
to having too many rejected bundles is invisible to individual
degree tests.

Thus a single preparation and relabeling works, for instance, for
all choices of agent-specific vertex terms at least one, residuals
in $[0,1/n]$, and bonuses on each agent's marks in $[H_i,H_i+1]$
for arbitrary $H_i\ge0$. Indeed $\ell_i\ge2$ and $W_i\le1$.
The example permits unbounded value ratios, strict and different
rankings, and crossing class constraints. Making each $H_i$ large
enough relative to the other terms also puts it in the regime
of the converse.

Failure of a cut certificate under (Q3) supplies a particular
preparation that cannot be repaired by permuting bundles. Whether
another preparation works is a separate existence question.

\clearpage
\section{Exact quotas and robust allocation}\label{sec:fair}
There are $2n$ goods and $n$ agents. A preparation pairs up the goods
along edges of a fixed graph. It must use exactly $k$ distinguished
edges and obey given affine binary conditions on the edge indicators.
Assume at least one legal preparation exists. Valuations are
nonnegative and additive, with the value of each good affine on a
common parameter polytope $P$. The problem is

\[
 \forall x\in P\quad\forall\text{ legal preparations }\mathcal B
 \quad\exists\text{ an EFX assignment of }\mathcal B .
\]

No agent needs to know the assignment before the values and preparation
are revealed. The graph itself and its legality constraints stay fixed.

Suppose the agents are divided into $h$ lists. Within each list,
order them so that for every parameter the set of pairs acceptable
to an agent contains the set acceptable to the preceding agent.
Here a pair $e=\{g,g'\}$ is acceptable exactly when

\[
 v_i(g)+v_i(g')\ge v_i(f)\qquad\text{for every good }f .
\]

This follows from the two-good argument in Section~\ref{sec:quotas}.
Identical valuation types are one way to obtain such lists. More
generally it suffices that the \textbf{acceptable sets} nest as stated.
For affine valuations a proposed inclusion can be tested by asking
whether the earlier agent's weak inequalities and any one strict
failure for the later agent can hold together.

\textbf{Corollary.} For fixed $h$ and parameter dimension, under the
piece and cut bounds of the preceding section, the displayed
assertion has a polynomial size rational linear test. The pairing
graph need not be bipartite. Without the parity constraints the same
conclusion holds for a bipartite graph with a common-sign signing.

\textbf{Proof.} For a nonempty coalition $S$ let $F_S(x)$ consist of
the edges rejected by every member. Hall's criterion from Section~\ref{sec:quotas}
requires fewer than $t=n-|S|+1$ such pairs in each legal preparation.
Enlarge $S$ to the union of the prefixes ending at its last member
in each represented list. This leaves $F_S(x)$ unchanged and can
only decrease $t$. Thus at most $(n+1)^h$ prefix choices suffice,
independently of the number of preparations.

For such a coalition give each edge the weight

\[
 z^{[e\ \mathrm{distinguished}]}\,w^{[e\in F_S(x)]}.
\]

Apply the corrected matching sum of Section~\ref{sec:signs}, or the common-sign
determinant in the stated special case. Use interpolation at
$(n+1)^2$ positive integer pairs. Sum the coefficients at $z^k w^j$
over $j\ge t$. All have one sign, so the resulting scalar vanishes
precisely when there is no violating preparation for this coalition.
Weights use only the acceptance bits above. In fact the second factor
is $1+(w-1)\prod_{i\in S}(1-\delta_{ie})$, where $\delta_{ie}$
is the acceptance bit. Serial composition represents this product.

To test \textbf{zero} of a path sum, impose $Bu=e_t$ and $e_s^Tu=0$
in the switch construction. Stack these systems independently for
all the prefix coalitions with their targets concatenated. On the
generic part of $P$ the resulting span test is exactly the desired
one. Success of the allocation assertion is closed, being a finite
intersection over preparations of finite unions over assignments of
closed comparison sets. Consequently the earlier density argument
and Section~\ref{sec:filling} prove the claim over the entire domain. $\square$

Under the given structural bounds a preparation can be obtained
by checking the exact cost sum alone
and deleting unnecessary edges. For any realized values and any
legal preparation, ordinary matching between agents and pairs returns
an EFX assignment. Even when each of the two graph problems is simple,
their roles differ. The first chooses pairs of goods under global
restrictions. The second chooses agents for those pairs. Confusing
their quantifiers would lose the guarantee for every preparation.

\subsubsection{A sharp threshold with a changing assignment}

Take $n=2m$ agents and a graph consisting of $m$ disjoint four-cycles
of goods. In each cycle put two adjacent gold goods and two adjacent
silver goods. Mark only the gold-gold edge distinguished. A local
pairing gives one pair of each pure color or two mixed pairs. Hence
a legal preparation at count $k$, for $0\le k\le m$, has $k$ pairs
of each pure color and $2(m-k)$ mixed pairs.

Let $s$ agents value each gold good at $x$ and each silver good at
$1-x$, for a common $x\in[0,1]$. The remaining agents value every
good at one. At $x=1$ exactly $2m-k$ pairs can serve the first group.
At $x=0$ the same number can serve them, with the opposite pure
color. At intermediate values every mixed pair and every pair of
the more valuable color serves them. Thus the exact threshold for
universal relabeling is

\[
                       s\le 2m-k .
\]

For $k>0$ and equality, no fixed assignment to a given preparation
works at both endpoints. Yet every such preparation works after
relabeling, and changing the exact quota can destroy that guarantee.

\clearpage
\section{Tests of the hypotheses and a composite certificate}
\label{sec:checks}

We conclude with examples in which the distinctions in the earlier
results are visible in a small system. We then describe the data
needed for a single positive certificate of the two-quantifier
allocation assertion.

\subsection{Failure of a vertex test}

On $P=[0,1]$ take scalar label one on $[0,1/3]$ and $[2/3,1]$.
Every vertex of $P$ succeeds. Yet in the nerve with the two marked
facets, the edge carrying the left endpoint has no path to the edge
carrying the right endpoint. The scalar incidence equations are
inconsistent. A row functional equal to one on the left component
and zero elsewhere annihilates every edge boundary and is nonzero
on the boundary target. Thus the negative witness uses no information
about the size of the uncovered interval.

The opposite endpoint phenomenon occurs with open regions. A scalar
column available on $(0,1]$ succeeds on every full-dimensional chamber
cut out by the endpoints but fails at zero. In particular the
inference from a dense set of successes to universal success needs
closedness or a separately proved substitute. Replacing strict
comparisons by weak ones silently in a parameter model can change
the answer.

\subsection{Tie handling in a switch}

Let $\delta$ be the bit for $x\ge0$ on $[-1,1]$. A circuit using
both $\delta$ and $1-\delta$ may carry the product
$\delta(1-\delta)$, identically zero on legitimate inputs. The
linear system for nonvanishing of a length-two path with these
two weights fails everywhere away from zero. If both modes are
available at zero, use the on mode for the first occurrence and
the off mode for the second. This gives the fictitious path value
one. The private equations do not prevent this choice when the
two copies for each occurrence are available simultaneously.

This does not impair the universal test for a predicate with closed
success locus, since the discrepancy is on a proper hyperplane.
It does prevent reading a matching or a decoder directly from an
arbitrary linear witness at a tie. To recover a witness there, let
$x$ be the desired point and choose $y$ in the relative interior of
the polytope off all proper switch hyperplanes. For small positive
$\epsilon$, the point
\[
                   (1-\epsilon)x+\epsilon y
\]
lies in one generic chamber. For each comparison zero at $x$ its
strict sign is the sign at $y$. For a nonzero comparison at $x$
the sign stays constant for sufficiently small $\epsilon$.
If all options have closed validity regions and a chosen option
depends only on the bits of that chamber, its validity extends
to $x$. For an assignment of a particular preparation use the
assignment found in that chamber, or solve the acceptance matching
directly at $x$.

\subsection{A branch that must wait}

Take $V$ with basis $e_1,e_2$. At stage zero one may commit a
multiple of $e_2$. At the last stage the left side of an interval
offers $e_1$ and the right side offers $e_1+e_2$, both available
at the midpoint. The target is $e_1$. Pointwise the first
coefficient can be zero on the left and $-1$ on the right, giving
success if the commitment is delayed. With the stated order, the
left forces zero and the right forces $-1$. These differ over
every field. In terms of the recursion, the intersection of the
two one-dimensional spaces is zero, so the admissible initial
demands are just the multiples of $e_2$.

An intermediate revelation can change that answer. Let a first
parameter $x$ control the left and right offers just described.
Withhold a second independent parameter $y$, and replace each last
offer $a$ by two copies of $a$, available on the two closed halves
of the $y$ interval, respectively. Commit the coefficient of $e_2$
after seeing $x$ but before seeing $y$. At each $x$ the intersection
over $y$ retains exactly the original last-stage span. A successful
policy now exists. Eliminating $x$ and $y$ as one variable before
adding the commitment would reject it. The example has no exceptional
field behavior and keeps the covers closed throughout.

\subsection{A small polynomial filling with a genuine mixed term}

For $d=1$ take two copies of each half of the interval, with
vectors $u=e_2$ and $v=e_1-e_2$ on each half. Give the target
$e_1$ to both endpoints, denoted $L,R$. Use subscripts $0,1$ for
the two halves. Normalize $X(e_1)=1$ and write $X(e_2)=Y$.
Consider the following formal zero-chains of mass one:
\[
  U_j=Y[u_j]+(1-Y)[v_j]\qquad(j=0,1).
\]
An explicit filling is
\[
             [[L],U_0]+[U_0,U_1]+[U_1,[R]] .
\]
Here brackets between zero-chains mean bilinear expansion into
oriented edges, with $[[L],U_0]$ using the single vertex $L$.
All four edges in the middle expansion exist because the halves
meet at the midpoint. Its boundary is $U_1-U_0$ and the other terms
cancel it leaving $[R]-[L]$. The edge joining $u_0$ to $v_1$
has coefficient $Y(1-Y)$. Over $\F_2$ this polynomial vanishes
at both scalar evaluations, but its formal coefficient is not zero.
In the incidence version all eight path edges have scalar coefficient
one with the indicated orientations. At the left endpoint the vector
equation reads $-u-v=-e_1$, and at an interior vertex it reads
$e_1-u-v=0$ or its negative. This illustrates the effect of facewise
cancellation in an example with two genuine response types.

\subsection{An end-to-end verification procedure}

Consider the assertion in Section~\ref{sec:fair} with a fixed number
of lists and a fixed parameter dimension. To state precisely what
a positive linear certificate establishes, suppose the input includes
a tree of pieces, vertex orders and diagonals, or a plane bipartite
embedding giving the signing. Assume all valuation data rational
affine on a specified rational polytope. A verifier can proceed in
the following order.

\begin{enumerate}
\item Check nonnegativity of each value on the polytope. For adjacent
agents in a list, each pair and each candidate good witnessing a
strict failure, check the infeasibility of the earlier weak tests
together with that strict failure for the later agent. These are
bounded-dimensional affine problems. Check a legal preparation if
nonvacuity is required.
\item Form the incidence-agreement rows for the pieces. Include
the prescribed affine binary equations, assigning each exterior
bit to one of its copies in any global test. Redundant equations
may be retained. If the affine system is inconsistent no preparation
can satisfy it. For the signed version obtain the intersection
dimensions and local ranks by binary elimination. The rank bounds
are efficiency hypotheses, and the exact formulas hold even if
a bound is large.
\item For each nonempty prefix coalition, use the two evaluation
variables and form the path sum extracting all violating counts.
At a generic point its sign or nonnegativity proves that zero is
equivalent to absence of every violation for this coalition.
Every stage of this construction has a specified algebraic operation,
including the rational interpolation constants. No evaluations at
random parameter points are part of the certificate.
\item Convert the path equations into columns, retaining a separate
private row for each occurrence of a switch. Require vanishing
of every path output. Stack all targets and all private equations
before doing the geometric elimination. Every switched occurrence
of a comparison uses the same polytope or the opposite closed
halfspaces on the common domain.
\item Build the small incidence matrix of Theorem~\ref{th:main}
with this stacked target. A supplied coefficient vector is checked
by the signed vector sums on all ridges. To verify a sparse
positive certificate one can instead supply just its nonzero
simplices with intersection witnesses. Accumulate their boundaries
in a dictionary indexed by the ridge sets, also inserting all
nonzero entries of the chosen boundary cycle. Ridges outside this
union have both sides zero. The boundary class itself must still
be verified on the marked nerve.
\end{enumerate}

With a common-sign signing supplied for a general graph in place
of an embedding, validity of the signing is a hypothesis unless
it too is verified. The upper bounds in the earlier application
count the sizes of the resulting systems. They exclude a search over every
possible tree, order or choice of signs.

For a negative result one can instead supply a point of the polytope,
one legal preparation, and a coalition seeing fewer acceptable
positions than its size. These are checked directly from the
valuation and preparation data. Such a witness exists with a rational
point of polynomial bit length. Indeed a failed universal assertion
has a generic failing chamber by closedness of universal success.
Inside that chamber all acceptance bits are fixed. A maximizer of
common slack at a rational basic solution gives a point of the
required size. A violating coalition can then be found by the
ordinary alternating-path proof of Hall's theorem. If an explicit
recovery of a violating preparation is required under the stated
numerical hypotheses, extract the nonzero count for a violating
coalition and delete edges while keeping the set of violating preparations
for that coalition nonempty. Each deletion test uses
the original signing or the same piece data with deleted weights
zero. The remaining edges form one legal violating preparation.

\subsection{What survives the reductions}

The basic certificate permits the linear combination of available
vectors to vary throughout a continuum, with no regularity required
of the coefficients. The sequential version permits dependence on
revealed history only. In the matching application the polynomial
system tests the existence of a combinatorial response, with ties
resolved using closedness. In the allocation application the matching
that chooses goods is under a universal quantifier and the assignment
of goods to agents under an existential one. In none of these cases
does the final coefficient vector purport to encode one fixed
response valid for all realizations.

\subsection{Questions left by the quantitative bounds}

The lower bounds in this paper attach to different models. In the
intersection model the threshold example distinguishes orders $d$
and $d+1$ of geometric queries. It leaves the number of queries at
order $d+1$ open. In the polynomial construction the obstruction
protects a degree bound for a prescribed ideal. The small incidence
matrix already shows that a high polynomial degree can coexist with
few columns. In the character model the adversary varies individual
Fourier answers independently. A particular family of local matching
generators can satisfy identities that invalidate that adversary.

One question is whether the full subspace $U_S$ has an efficient
single-matrix representation over $\Q$ from the marked nerve alone.
More precisely, for fixed $d$ can one construct matrices $T,M$ of
size polynomial in $m+f+r$, with columns gated by conjunctions of
bounded length, such that
\[
                U_S=\{v:Tv\in\im M_S\}
\]
for every filter $S$? The adaptive recovery theorem changes selected
labels while using the filter. The arrangement argument needs more
geometric information. The homogeneous construction places a pure
power on the right hand side. Each solves a related problem, and
none answers this precise question in characteristic zero.

A second question concerns the union of dual obstruction spaces on
a cut. A finite-field interface permits literal enumeration of the
boundary values. Over an infinite field one could transmit a union
of linear spaces, discarding members contained in others. Joins
would use linear elimination for each pair of members, followed by
containment checks. Bounding the number of surviving members on a
natural class of uncertainty systems would extend the reach of the
network theorem. The example with two axes explains why simply
taking their span can produce a false negative.

\clearpage
\phantomsection

\end{document}